\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[scaled=0.94]{zi4}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\newcommand{\lean}[1]{\mbox{\texttt{#1}}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\area}{\operatorname{area}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{maincorollary}{Corollary}{Corollaries}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}

\title{\textbf{A three-letter obstruction to syzygy realization\\ in the three-body problem}}
\author{Chih-Yao Wu\thanks{Correspondence: andersonwu2000@gmail.com. See \cref{sec:contrib}.}}
\date{December 2026}
\hypersetup{pdftitle={A three-letter obstruction to syzygy realization in the three-body problem},
  pdfauthor={Chih-Yao Wu}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
The syzygy sequence of a planar three-body orbit records the middle body at each collinear
instant, retaining repeated letters. Problem~4 of Albouy, Cabral and Santos asks which sequences
can occur at zero angular momentum and negative energy. For masses $(\eps a,1,\eps c)$ with
$a,c>0$ and $0<\eps\le 1/(100(a+c))$, we prove that no collision-free orbit with zero angular
momentum and nonpositive energy has three consecutive syzygies with the heavy body $B$ in the
middle. If two consecutive syzygies both have $B$ in the middle,
the distance from $B$ to the nearer light body
must increase at the start and decrease at the end. This rules out the block $BBB$ and gives
counterexamples to all three realization statements in Problem~4 for prescribed positive masses.
For every positive mass triple, every two-letter word occurs on a compact interval at zero
angular momentum and negative energy. Thus three is the shortest length at which local
realization can fail. The negative-energy exclusion, its consequences for Problem~4 and the
two-letter realization theorem are formalized in Lean~4 with Mathlib.
\end{abstract}

\section{Introduction}\label{sec:intro}

Three point masses $A$, $B$, $C$ move in the plane under Newton's law of gravitation, with centre
of mass at rest at the origin, zero angular momentum and negative energy. A \emph{syzygy} is an
instant at which the three bodies are collinear. At a collision-free syzygy exactly one body lies
strictly between the other two, and we record its label. Montgomery proved, for arbitrary positive
masses, that every solution with zero angular momentum and negative energy, defined on its maximal
interval of existence and continued through binary collisions (which count as syzygies), has a
syzygy unless it is Lagrange's equilateral homothetic solution \cite{Mon07}. For collision-free solutions that are not identically collinear,
the syzygies are isolated (\cref{lem:transverse}). The \emph{syzygy sequence} records the middle
bodies in temporal order.

Problem~4 in the list of Albouy, Cabral and Santos \cite{ACS}, posed by Montgomery, reads:
\begin{quote}
In the 3-body problem with zero angular momentum and negative energy, are all bi-infinite syzygy
sequences realized by collision-free solutions? Are all periodic sequences realized by periodic
solutions? Are all finite syzygy sequences realized by solutions asymptotic to an equilateral
triple collision when time increases and when time decreases?
\end{quote}
Its commentary notes that a collision-free solution ``yields a bi-infinite sequence, such as
..123231122.. in the symbols 1, 2, 3'', the labels of the middle bodies of its syzygies in temporal
order.

Moeckel and Montgomery proved that, for fixed negative energy, equal or nearly equal masses and
every sufficiently small nonzero angular momentum, every reduced free homotopy class is realized by
a periodic solution modulo rotation; consequently every periodic \emph{reduced} syzygy sequence, in
which repeated letters are cancelled in pairs, is the reduced syzygy sequence of such a solution
\cite{MM15}. Repeated letters do occur at zero angular momentum: Moeckel, Montgomery and
Venturelli showed that an open, unbounded set of initial conditions with negative energy and zero
angular momentum gives rise to two consecutive syzygies of the same type \cite{MMV}.

We ask each question for every prescribed triple of positive masses, recording all syzygies
in order. When one mass dominates, we find a forbidden block of three equal letters.

\subsection{Main results}

Three syzygies $t_-<t_0<t_+$ of a solution are \emph{consecutive} if the solution is defined and
collision-free on $[t_-,t_+]$ and $t_0$ is its only syzygy in the open interval $(t_-,t_+)$.

\begin{maintheorem}\label[maintheorem]{thm:A}
Let $a,c>0$ and $0<\eps\le 1/(100(a+c))$, and let the masses of $A$, $B$, $C$ be
$(\eps a,1,\eps c)$. No solution with zero angular momentum and nonpositive energy has three
consecutive syzygies with $B$ in the middle.
\end{maintheorem}

\begin{maincorollary}\label[maincorollary]{cor:B}
Let $a$, $c$, $\eps$ be as in \cref{thm:A}. At the masses $(\eps a,1,\eps c)$, no syzygy sequence
containing three consecutive letters $B$ is realized by a collision-free solution in any of the
three senses of ACS Problem~4, made precise in \cref{def:acs}. Hence, in each of the three senses,
the statement that every syzygy sequence is realized at every positive mass triple is false.
\end{maincorollary}

\Cref{cor:B} concerns raw syzygy sequences, in which repeated letters are kept as in the example
of the commentary, and solutions without collisions on the interval where their syzygies are
recorded. A recording that continues solutions through regularized binary collisions and skips
the collisions is not considered here. The argument leaves open the case of equal masses and the question of whether a single
mass triple can realize all sequences.

A \emph{word} is a finite sequence $w_1\cdots w_n$ of letters in $\{A,B,C\}$, repeated letters
being kept. A syzygy $t$ of a solution $q$ is \emph{transverse} if the function
$t\mapsto\area(q(t))$ of \cref{subsec:syzygies} has nonzero derivative at $t$. A solution $q$
\emph{realizes} the word $w_1\cdots w_n$ on a compact interval $[t',t'']$ if $q$ is defined on
$[t',t'']$, the configurations $q(t')$ and $q(t'')$ are not collinear, and the syzygies of $q$ in
$[t',t'']$ are exactly $n$ transverse instants $t_1<\dots<t_n$, with $w_\nu$ in the middle of
$q(t_\nu)$ for each $\nu$.

\begin{maintheorem}\label[maintheorem]{thm:C}
Let $m_A,m_B,m_C>0$. Every word of length two is realized on a compact interval by a solution
with zero angular momentum and negative energy.
\end{maintheorem}

Restricting the interval to a neighbourhood of one of its two syzygies realizes every word of
length one, while a realization of $BBB$ would give three consecutive $B$-syzygies, which
\cref{thm:A} excludes at the masses $(\eps a,1,\eps c)$; three is therefore the shortest length of
a word that is not realized on a compact interval at every positive mass triple.

\subsection{The one-sided return theorem}

A \emph{$BB$ interval} of a solution is a compact interval of positive length on which the
solution is defined, whose endpoints are syzygies with $B$ in the middle and whose interior
contains no syzygy; after a translation of time it has the form $[0,b]$ with $b>0$. Let $d(t)$ be the distance from $B$ to the nearer of $A$ and $C$, and write
$\dot d(t^+)$ and $\dot d(t^-)$ for its right and left derivatives, which exist at every
collision-free instant (\cref{lem:min}).

\begin{theorem}[One-sided return theorem]\label{thm:onesided}
Let the masses of $A$, $B$, $C$ be $(m_A,1,m_C)$ with $m_A,m_C>0$ and $m_A+m_C\le 1/100$. For every
solution with zero angular momentum and nonpositive energy and every $BB$ interval $[0,b]$
of it,
\[
  \dot d(0^+)>0\qquad\text{and}\qquad \dot d(b^-)<0 .
\]
\end{theorem}

\Cref{thm:A} follows at once, since $m_A+m_C=\eps(a+c)\le1/100$ at the masses $(\eps a,1,\eps c)$.
At the middle syzygy $t_0$ of three consecutive $B$-syzygies $t_-<t_0<t_+$, the intervals
$[t_-,t_0]$ and $[t_0,t_+]$ are $BB$ intervals, and \cref{thm:onesided}, applied after
translations of time, would give $\dot d(t_0^-)<0<\dot d(t_0^+)$. Since $d$ is the minimum of two
smooth functions, its right derivative never exceeds its left derivative (\cref{lem:min}), a
contradiction. A single return to $B$ is not excluded; what fails is
a $B$-syzygy followed by returns to $B$ in both time directions.

The mechanism behind \cref{thm:onesided} is as follows. Let $u_i=q_i-q_B$ for $i\in\{A,C\}$, and
let $\varphi$ be the angle at $B$ from $-u_A$ to $u_C$, which is zero at a $B$-syzygy. For each
light body $i$ with partner $j$, let $Y_i$ be the position of $j$ relative to the centre of mass of
$i$ and $B$, let $\theta_i$ be the angle between $-u_i$ and $Y_i$, and let $h_i$ be the angular
momentum of $u_i$, oriented so that $h_i>0$ contributes positively to $\dot\varphi$. Zero total angular momentum
gives the exact identity
\[
  \dot\theta_i=\Big(\frac1{|u_i|^2}+\frac{\kappa_i}{|Y_i|^2}\Big)h_i,\qquad\kappa_i>0,
\]
so that $\theta_i$ moves in the direction of $h_i$, while the torque on $h_i$ comes from the
other light body only and is small. On a $BB$ interval the angles start and end at zero, so $h_i$
must change sign. Suppose the nearer distance $d$ does not increase at the start. We track a
weighted angular momentum $P$ of the nearer body. It starts positive and can jump only upwards
when the nearer body changes, yet its left limit must vanish at some time $T$.
Using a time change adapted to $d$, we show that the small torque forces $d$ to grow by a
factor of at least $63$ after a minimum. We rescale the minimum distance to one and follow the
body that is nearer immediately after the minimum, even if its partner later comes closer.
The bound $2\pi/3$ on the Jacobi angles forces this body's initial speed to exceed the
Keplerian escape speed. A lower bound on its distance over this finite interval then makes the total loss of
momentum too small for the left limit of $P$ to fall to $1/2$ or below, as required by
the time-change estimate.
This contradiction proves the initial increase. Time reversal gives the final decrease.

\Cref{sec:setting} fixes the model, \cref{sec:proof} proves \cref{thm:onesided},
\cref{sec:acs} proves \cref{cor:B}, \cref{sec:two} proves \cref{thm:C}, and \cref{sec:formal}
describes the formalization.

\section{Setting}\label{sec:setting}

\subsection{The model}\label{subsec:model}

We identify the plane with $\C$. For $z_1,z_2\in\C$ write $z_1\cdot z_2=\Re(\conj{z_1}z_2)$ and
$z_1\times z_2=\Im(\conj{z_1}z_2)$, and for $z\neq0$ put $K(z)=z/|z|^3$. The bodies are $A$, $B$, $C$,
with positive masses $m_A$, $m_B$, $m_C$ and total mass $M=m_A+m_B+m_C$. A configuration
$q=(q_A,q_B,q_C)\in\C^3$ is collision-free if its three points are distinct. Newton's equations
are
\begin{equation}\label{eq:newton}
  \ddot q_k=\sum_{k'\neq k}m_{k'}K(q_{k'}-q_k)\qquad(k\in\{A,B,C\}).
\end{equation}

\begin{definition}[Solutions]\label[definition]{def:solution}
A \emph{solution} is a $C^2$ map $q\colon\Omega\to\C^3$ on an open interval $\Omega\subseteq\R$ such that
$q(t)$ is collision-free and satisfies \eqref{eq:newton} for every $t\in\Omega$, and
$\sum_km_kq_k(t)=0$ for every $t\in\Omega$.
\end{definition}

The energy and the angular momentum of a solution,
\[
  H=\frac12\sum_km_k|\dot q_k|^2-\sum_{k<k'}\frac{m_km_{k'}}{|q_k-q_{k'}|},\qquad
  J=\sum_km_k\,q_k\times\dot q_k,
\]
are constant. The right-hand side of \eqref{eq:newton} is real-analytic on the open set of
collision-free configurations, so a solution is determined by its position and velocity at one
instant \cite{Hartman}.

\begin{lemma}[Symmetries]\label[lemma]{lem:sym}
Let $q$ be a solution on $\Omega$ with energy $H$ and angular momentum $J$, and let $\ell>0$.
\begin{enumerate}[label=(\roman*)]
\item $t\mapsto q(-t)$ is a solution on $-\Omega$ with energy $H$ and angular momentum $-J$.
\item $t\mapsto\conj{q(t)}$ is a solution on $\Omega$ with energy $H$ and angular momentum $-J$.
\item $t\mapsto\ell\,q(\ell^{-3/2}t)$ is a solution on $\ell^{3/2}\Omega$ with energy $H/\ell$
  and angular momentum $\ell^{1/2}J$.
\item For $\tau\in\R$, $t\mapsto q(t+\tau)$ is a solution on $\Omega-\tau$ with energy $H$ and
  angular momentum $J$.
\end{enumerate}
Each of these maps preserves collinearity and the middle body of a collinear configuration.
\end{lemma}

\begin{proof}
Equation \eqref{eq:newton} is autonomous and invariant under time reversal; use
$K(\conj z)=\conj{K(z)}$ and $K(\ell z)=\ell^{-2}K(z)$, and substitute in $H$ and $J$.
\end{proof}

\subsection{Syzygies}\label{subsec:syzygies}

For $q\in\C^3$ let $\area(q)=(q_B-q_A)\times(q_C-q_A)$, twice the signed area of the triangle
$q_Aq_Bq_C$. A configuration is \emph{collinear} if $\area(q)=0$, and body $k$ is \emph{in the
middle} of $q$ if $q_k$ lies on the open segment between the other two points. A \emph{syzygy} of a
solution $q$ is an instant $t$ with $\area(q(t))=0$; it is a \emph{$B$-syzygy} if $B$ is in the
middle of $q(t)$. Consecutive syzygies and $BB$ intervals are defined in \cref{sec:intro}; three
$B$-syzygies $t_-<t_0<t_+$ are consecutive exactly when $[t_-,t_0]$ and $[t_0,t_+]$ are $BB$
intervals.

\subsection{Relative coordinates}\label{subsec:relative}

From now on until the end of \cref{sec:proof}, $m_B=1$, and we write $m=m_A+m_C$, so that $M=1+m$.
The letters $i$, $j$ always denote the two distinct elements of $\{A,C\}$, and every statement
written with $i$ and $j$ holds for both assignments. Put
\[
  u_i=q_i-q_B,\qquad r_i=|u_i|,\qquad \rho=|u_A-u_C|,\qquad d=\min(r_A,r_C),\qquad D=\max(r_A,r_C).
\]
Subtracting the acceleration of $B$ from that of $i$ in \eqref{eq:newton} gives
\begin{equation}\label{eq:force}
  \ddot u_i=-\mu_iK(u_i)+f_i,\qquad \mu_i=1+m_i,\qquad f_i=m_j\big(K(u_j-u_i)-K(u_j)\big).
\end{equation}
For velocities of zero total momentum, Lagrange's identity
$M\sum_km_k\conj{q_k}\dot q_k=\sum_{k<k'}m_km_{k'}\conj{(q_k-q_{k'})}(\dot q_k-\dot q_{k'})$ holds
for every configuration, because the difference of the two sides is
$\conj{(\sum_km_kq_k)}(\sum_km_k\dot q_k)=0$. Its real part
with $\dot q$ in place of $q$, and its imaginary part, give
\begin{align}
  2M\sum_k\frac{m_k}2|\dot q_k|^2&=m_A|\dot u_A|^2+m_C|\dot u_C|^2+m_Am_C|\dot u_A-\dot u_C|^2,
  \label{eq:kinetic}\\
  MJ&=m_A\,u_A\times\dot u_A+m_C\,u_C\times\dot u_C+m_Am_C\,(u_C-u_A)\times(\dot u_C-\dot u_A).
  \label{eq:angmom}
\end{align}
Consequently, if $H\le0$, then dropping the last term of \eqref{eq:kinetic},
\begin{equation}\label{eq:energy}
  m_A|\dot u_A|^2+m_C|\dot u_C|^2\le 2M\Big(\frac{m_A}{r_A}+\frac{m_C}{r_C}+\frac{m_Am_C}{\rho}\Big).
\end{equation}
In relative coordinates $B$ is in the middle exactly when $\conj{u_A}u_C$ is a negative real number,
and $\area(q)=-u_A\times u_C$.

\subsection{The nearer distance}\label{subsec:min}

\begin{lemma}\label[lemma]{lem:min}
Let $q$ be a solution on $\Omega$. At every $t\in\Omega$ the function $d$ has a right derivative
$\dot d(t^+)$ and a left derivative $\dot d(t^-)$, and $\dot d(t^+)\le\dot d(t^-)$.
\end{lemma}

\begin{proof}
The functions $r_A$, $r_C$ are smooth on $\Omega$. If $r_A(t)\neq r_C(t)$, then $d$ coincides with one
of them near $t$. If $r_A(t)=r_C(t)$, then $d(t+\tau)=d(t)+\min(\tau\dot r_A(t),\tau\dot r_C(t))+o(\tau)$,
so $\dot d(t^+)=\min(\dot r_A(t),\dot r_C(t))$ and $\dot d(t^-)=\max(\dot r_A(t),\dot r_C(t))$.
\end{proof}

\subsection{Continuous dependence}\label{subsec:ode}

We use continuous dependence on initial data and parameters, and the analyticity of solutions of
analytic equations, in the following form; parameters are included as components of the state
with zero derivative.

\begin{lemma}\label[lemma]{lem:ode}
Let $\mathcal V$ be a $C^1$ vector field on an open subset $\mathcal O$ of a finite-dimensional
normed space, and let $y^\circ\colon[\tau_-,\tau_+]\to\mathcal O$ be a solution of $\dot y=\mathcal V(y)$.
\begin{enumerate}[label=(\alph*)]
\item There are $\Delta>0$ and an integer $\mathfrak n\ge1$ such that for every $y_0$ with
  $|y_0-y^\circ(\tau_-)|\le2^{-\mathfrak n-1}\Delta$ the solution $y$ with $y(\tau_-)=y_0$ exists on
  $[\tau_-,\tau_+]$, stays in $\mathcal O$, and satisfies
  $|y(t)-y^\circ(t)|\le2^{\mathfrak n}|y_0-y^\circ(\tau_-)|$ for $\tau_-\le t\le\tau_+$.
\item If the space is complex and $\mathcal V$ is holomorphic, then every $t'\in[\tau_-,\tau_+]$ is the
  centre of an open disc in $\C$ carrying a holomorphic map that agrees with $y^\circ$ at the
  real points of the disc in $[\tau_-,\tau_+]$; in particular $y^\circ$ is real-analytic.
\end{enumerate}
\end{lemma}

\begin{proof}
By compactness there is $\Delta>0$ such that the set $\mathcal K$ of points at distance at most
$\Delta$ from $y^\circ([\tau_-,\tau_+])$ is a compact subset of $\mathcal O$. Let $c_0$ and $c_1$ bound
$|\mathcal V|$ and the operator norm of its derivative on $\mathcal K$, and choose $\mathfrak s>0$ with
$\mathfrak sc_0\le\Delta/4$ and $\mathfrak sc_1\le1/2$.

\emph{Step.} Let $t'\in[\tau_-,\tau_+]$, let $\mathcal B$ be the closed ball of radius $\Delta$ about
$y^\circ(t')$, which lies in $\mathcal K$, and let $|z-y^\circ(t')|\le\Delta/2$. Let $\mathcal S$ be either a
real interval $[t',t'+\mathfrak s']$ with $\mathfrak s'\le\mathfrak s$, or, in case (b), the closed disc of
radius $\mathfrak s$ about $t'$ in $\C$. On the space of continuous maps $\mathcal S\to\mathcal B$, holomorphic
in the interior in case (b), with the supremum distance, put
$(\mathcal P_zy)(t)=z+\int_{t'}^t\mathcal V(y(\tau))\dd\tau$, the integral being taken along the segment from
$t'$ to $t$. This space is complete, uniform limits of holomorphic maps being holomorphic. Since
the segments have length at most $\mathfrak s$, $\mathcal P_zy$ takes values within
$\Delta/2+\mathfrak sc_0<\Delta$ of $y^\circ(t')$, and since $\mathcal B$ is convex and $\mathcal V$ is
$c_1$-Lipschitz on it, $\mathcal P_z$ contracts distances by a factor at most $1/2$. Its fixed point
solves $\dot y=\mathcal V(y)$ with value $z$ at $t'$ on the real points of $\mathcal S$. With
$z=y^\circ(t')$ the fixed point agrees with $y^\circ$ there, by uniqueness; this proves (b). For two
values $z$, $z'$ the fixed points $y$, $y'$ satisfy
$\sup|y-y'|\le|z-z'|+\tfrac12\sup|y-y'|$, so $\sup|y-y'|\le2|z-z'|$: the error at most doubles over
one step.

(a) Choose $\tau_-=\mathfrak t_0<\mathfrak t_1<\dots<\mathfrak t_{\mathfrak n}=\tau_+$ with steps at most
$\mathfrak s$, and let $\mathfrak e=|y_0-y^\circ(\tau_-)|\le2^{-\mathfrak n-1}\Delta$. By induction on
$\nu$, the error at $\mathfrak t_{\nu-1}$ is at most $2^{\nu-1}\mathfrak e\le\Delta/4$, so the step applies
on $[\mathfrak t_{\nu-1},\mathfrak t_\nu]$ with $t'=\mathfrak t_{\nu-1}$, where the reference $y^\circ$ is the
fixed point for $z'=y^\circ(\mathfrak t_{\nu-1})$, and the error on $[\mathfrak t_{\nu-1},\mathfrak t_\nu]$ is at most
$2^\nu\mathfrak e\le2^{\mathfrak n}\mathfrak e$.
\end{proof}

\section{Proof of the one-sided return theorem}\label{sec:proof}

\subsection{Reduction and standing assumptions}\label{subsec:reduction}

By \cref{lem:sym}(i), time reversal maps a solution with $J=0$ and $H\le0$ to another one, maps
$BB$ intervals to $BB$ intervals, and exchanges $\dot d(t^+)$ with $-\dot d((-t)^-)$. It therefore
suffices to prove $\dot d(0^+)>0$. We argue by contradiction, and assume throughout this section:
\begin{itemize}
\item $m_A,m_C>0$, $m=m_A+m_C\le1/100$, and $q$ is a solution with $J=0$ and $H\le0$;
\item after a translation of time, $[0,b]$ is a $BB$ interval of $q$, and $\dot d(0^+)\le0$;
\item after the reflection of \cref{lem:sym}(ii), $u_A\times u_C<0$ on $(0,b)$.
\end{itemize}
The sign of $u_A\times u_C=-\area(q)$ is constant on $(0,b)$, since $q$ has no syzygy there, so
the reflection can be arranged; it does not change $d$. \Cref{tab:notation} collects the
quantities used in the proof.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{$}l<{$}p{0.58\textwidth}l@{}}
\toprule
\text{Symbol} & Meaning & Defined in\\
\midrule
m,\ M & $m_A+m_C$, total mass $1+m$ & \S\ref{subsec:relative}\\
u_i,\ r_i,\ \rho,\ d,\ D & relative positions, distances to $B$, distance $A$--$C$, nearer and farther distance & \S\ref{subsec:relative}\\
\mu_i,\ f_i & Kepler mass $1+m_i$ and perturbing force & \eqref{eq:force}\\
\varphi,\ h_i & angle at $B$ from $-u_A$ to $u_C$; oriented angular momenta & \S\ref{subsec:jacobi}\\
\alpha_i,\ \kappa_i,\ \chi_i,\ Y_i,\ p_i,\ \theta_i & Jacobi data and Jacobi angles & \S\ref{subsec:jacobi}\\
F_i,\ \Theta & angle correction and the matched angle & \S\ref{subsec:angle}\\
b_l,\ i_l & partition points and the nearer label on $[b_{l-1},b_l]$ & \cref{lem:pieces}\\
\gamma_i,\ P_i,\ P & weight, weighted angular momentum, its value for the nearer body & \S\ref{subsec:momentum}\\
T & first zero of $P(t^-)$ & \cref{lem:firstzero}\\
S,\ G,\ \mathcal E & time change $\int d^{-2}$, auxiliary function, set of large momentum & \cref{prop:window}\\
s,\ t_*,\ t_m,\ t_e,\ L & last large momentum, peak, minimum, end of the window, its length & \S\ref{subsec:window}\\
d_*,\ d_0 & maximum of $d$ on $[s,T]$, minimum of $d$ on $[0,t_*]$ & \cref{prop:window}\\
u,\ r,\ R,\ h,\ f,\ \mu & $u_i$, $r_i$, $r_j$, $h_i$, $f_i$, $\mu_i$ for the label $i$ fixed there & \S\ref{subsec:impulse}\\
V,\ W,\ \beta,\ E,\ Z,\ \Lambda & initial speed, $\max(V,3/2)$, $m_j/m$, impulse, speed at unit distance with the same Kepler energy, $\int d^{-2}$ & \S\ref{subsec:impulse}\\
t_f,\ \sigma,\ \hat e,\ \hat e^\perp,\ Q & speed bound: exit time, swept angle, frame, angular-momentum bound & \S\ref{subsec:speed}\\
\bottomrule
\end{tabular}
\caption{Notation of \cref{sec:proof}.}\label{tab:notation}
\end{table}

Two numerical consequences of $m\le1/100$ are used repeatedly: $1\le\mu_i\le M\le1.01$, and
$m_i/\mu_i\le 1/100$.

\subsection{Jacobi angles}\label{subsec:jacobi}

Since $-\conj{u_A}u_C$ has positive imaginary part $-u_A\times u_C$ on $(0,b)$ and is a positive real
number at $0$ and $b$, its argument
\[
  \varphi=\arg(-\conj{u_A}u_C)
\]
is continuous on $[0,b]$, vanishes at $0$ and $b$, and lies in $(0,\pi)$ on $(0,b)$. Thus
$\varphi$ is the oriented angle at $B$ from $-u_A$ to $u_C$, and
\begin{equation}\label{eq:rho}
  \rho^2=r_A^2+r_C^2+2r_Ar_C\cos\varphi,\qquad u_C\times u_A=r_Ar_C\sin\varphi .
\end{equation}
Define
\[
  h_A=-u_A\times\dot u_A,\qquad h_C=u_C\times\dot u_C,\qquad
  \alpha_i=\frac{m_i}{\mu_i},\qquad \kappa_i=\frac{m_iM}{m_j\mu_i^2},\qquad Y_i=u_j-\alpha_iu_i,
\]
\[
  p_i=\frac{r_i}{r_j},\qquad \theta_i=\arg\big(\ee^{\ii\varphi}+\alpha_ip_i\big),\qquad
  \chi_i=\frac1{r_i^2}+\frac{\kappa_i}{|Y_i|^2}.
\]
Here $Y_i$ is the position of $j$ relative to the centre of mass of $i$ and $B$.

\begin{lemma}\label[lemma]{lem:jacobi}
On $[0,b]$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item Each $\theta_i$ is continuous, $\theta_i(0)=\theta_i(b)=0$, and $0<\theta_i\le\varphi$ on $(0,b)$.
  Moreover $Y_i\neq0$; $\theta_A$ is the oriented angle from $-u_A$ to $Y_A$, and $\theta_C$ the
  oriented angle from $Y_C$ to $-u_C$.
\item The Jacobi angles and the angular momenta satisfy
  \begin{equation}\label{eq:jac}
    \dot\theta_i=\chi_ih_i,\qquad \dot h_i=m_j\,r_Ar_C\sin\varphi\,\big(\rho^{-3}-r_j^{-3}\big).
  \end{equation}
\item $h_i(0)>0$ and $h_i(b)<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose continuous functions $\psi_A,\psi_C$ on $[0,b]$ with $-u_A=r_A\ee^{\ii\psi_A}$,
$u_C=r_C\ee^{\ii\psi_C}$ and $\psi_C-\psi_A=\varphi$. For $y\ge0$ the number $\ee^{\ii\varphi}+y$ lies in
the closed cone spanned by $\ee^{\ii\varphi}$ and $1$, and is nonzero because $\varphi<\pi$; hence its
argument is continuous in $(\varphi,y)$, lies in $[0,\varphi]$, and is positive when $\varphi\in(0,\pi)$.
This gives the statements on $\theta_i$. Next,
\[
  Y_A=r_C\ee^{\ii\psi_A}\big(\ee^{\ii\varphi}+\alpha_Ap_A\big),\qquad
  Y_C=-r_A\ee^{\ii\psi_C}\big(\ee^{-\ii\varphi}+\alpha_Cp_C\big),
\]
so $Y_i\neq0$. With continuous choices of argument we have $\arg Y_A=\psi_A+\theta_A$ and $\arg Y_C=\psi_C+\pi-\theta_C$, while
$\arg(-u_C)=\psi_C+\pi$.

(b) For a nonvanishing $C^1$ curve $z$ in $\C$, a continuous argument of $z$ has derivative
$z\times\dot z/|z|^2$. Hence $\dot\psi_A=u_A\times\dot u_A/r_A^2=-h_A/r_A^2$ and
$\dot\psi_C=h_C/r_C^2$. Substituting $u_j=Y_i+\alpha_iu_i$ in \eqref{eq:angmom}, the mixed terms
cancel because $m_j\alpha_i=m_im_j(1-\alpha_i)$, and one obtains the Jacobi form of the angular
momentum
\[
  J=\frac{m_i}{\mu_i}\,u_i\times\dot u_i+\frac{m_j\mu_i}{M}\,Y_i\times\dot Y_i .
\]
Since $J=0$, $Y_i\times\dot Y_i=-\kappa_i\,u_i\times\dot u_i$; that is, $Y_A\times\dot Y_A=\kappa_Ah_A$
and $Y_C\times\dot Y_C=-\kappa_Ch_C$. Therefore
$\dot\theta_A=Y_A\times\dot Y_A/|Y_A|^2-\dot\psi_A=\chi_Ah_A$ and
$\dot\theta_C=\dot\psi_C-Y_C\times\dot Y_C/|Y_C|^2=\chi_Ch_C$. For the second identity,
$u_i\times K(u_i)=0$ and $u_i\times(u_j-u_i)=u_i\times u_j$ give
$u_i\times\ddot u_i=m_j\,(u_i\times u_j)(\rho^{-3}-r_j^{-3})$ by \eqref{eq:force}. With $h_A=-u_A\times\dot u_A$,
$h_C=u_C\times\dot u_C$ and \eqref{eq:rho}, both cases give \eqref{eq:jac}.

(c) Since $\theta_i(0)=0<\theta_i(t)$ for $t\in(0,b)$, we have $\dot\theta_i(0)\ge0$, and $\chi_i>0$
gives $h_i(0)\ge0$. Suppose $h_i(0)=0$. At $t=0$ the vectors $u_A$, $u_C$, $Y_i$ lie on a line
$\mathcal L$ through the origin; $u_i\times\dot u_i=0$ puts $\dot u_i$ on $\mathcal L$;
$Y_i\times\dot Y_i=-\kappa_iu_i\times\dot u_i=0$ puts $\dot Y_i$ on $\mathcal L$; and therefore
$\dot u_j=\dot Y_i+\alpha_i\dot u_i$ lies on $\mathcal L$. The reflection of the plane in $\mathcal L$
maps solutions of the system \eqref{eq:force} to solutions and fixes this initial state, so by
uniqueness $u_A$ and $u_C$ stay on $\mathcal L$, and $q$ is collinear on $[0,b]$. This contradicts the
absence of syzygies in $(0,b)$. Hence $h_i(0)>0$, and the same argument at $b$ gives $h_i(b)<0$.
\end{proof}

\subsection{The matched angle and its bound}\label{subsec:angle}

Let $F_i(x)=x+\arcsin(\alpha_i\sin x)$ for $x\in\R$, and
\[
  \Theta=\max\big(F_A(\theta_A),F_C(\theta_C)\big).
\]

\begin{lemma}\label[lemma]{lem:match}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $F_i$ is strictly increasing, and $|F_i'-1|\le\alpha_i$.
\item If $0\le\varphi<\pi$, $0\le y<1$ and $x=\arg(\ee^{\ii\varphi}+y)$, then $\varphi=x+\arcsin(y\sin x)$.
\item At every $t\in[0,b]$, if $r_i\le r_j$, then $F_i(\theta_i)\ge\varphi\ge F_j(\theta_j)$; thus
  $\Theta=F_i(\theta_i)\ge\varphi$, and at a tie $r_A=r_C$ both $F_A(\theta_A)$ and $F_C(\theta_C)$
  equal $\varphi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $F_i'(x)-1=\alpha_i\cos x\,(1-\alpha_i^2\sin^2x)^{-1/2}$, and $\cos^2x\le1-\alpha_i^2\sin^2x$, so
$|F_i'-1|\le\alpha_i<1$.

(b) The number $\ee^{-\ii x}(\ee^{\ii\varphi}+y)$ is positive, so its imaginary part
$\sin(\varphi-x)-y\sin x$ vanishes. The number $\ee^{-\ii\varphi}(\ee^{\ii\varphi}+y)=1+y\ee^{-\ii\varphi}$ has
argument $x-\varphi$ and positive real part $1+y\cos\varphi$, so $|\varphi-x|<\pi/2$. Hence
$\varphi-x=\arcsin(y\sin x)$.

(c) Let $x_i=\arg(\ee^{\ii\varphi}+\alpha_i)$; by (b) with $y=\alpha_i$, $F_i(x_i)=\varphi$. For fixed
$\varphi\in(0,\pi)$ the argument of $\ee^{\ii\varphi}+y$ is decreasing in $y\ge0$, since its cotangent
$(\cos\varphi+y)/\sin\varphi$ is increasing; for $\varphi=0$ it vanishes for all $y$. If $r_i\le r_j$,
then $p_i\le1$, so $\theta_i\ge x_i$ and $F_i(\theta_i)\ge F_i(x_i)=\varphi$ by (a). If $r_j\ge r_i$, then
$p_j\ge1$, so $\theta_j\le x_j$ and $F_j(\theta_j)\le\varphi$. At a tie both inequalities hold for both
labels.
\end{proof}

\begin{lemma}[Angle bound]\label[lemma]{lem:anglebound}
On $[0,b]$ we have $0\le\varphi\le\Theta\le2\pi/3$. Consequently $\cos\varphi\ge-1/2$,
\[
  \rho^2\ge r_A^2+r_C^2-r_Ar_C\ge\tfrac34D^2,\qquad\text{and}\qquad \rho\ge\tfrac{\sqrt3}2D\ge\tfrac{\sqrt3}2d .
\]
\end{lemma}

\begin{proof}
$\Theta$ is continuous on $[0,b]$ and vanishes at the endpoints, where $\varphi=\theta_i=0$. Let
$t_\Theta$ be a point where $\Theta$ attains its maximum, and suppose $\Theta(t_\Theta)>0$, so that
$t_\Theta\in(0,b)$. Let $i$ be a label with $r_i(t_\Theta)\le r_j(t_\Theta)$. By \cref{lem:match}(c),
$F_i(\theta_i(t))\le\Theta(t)\le\Theta(t_\Theta)=F_i(\theta_i(t_\Theta))$ for all $t$, so the smooth
function $F_i(\theta_i)$ has an interior maximum at $t_\Theta$. Its derivative is
$F_i'(\theta_i)\chi_ih_i$ with a positive continuous factor $F_i'(\theta_i)\chi_i$; hence
$h_i(t_\Theta)=0$, and $\dot h_i(t_\Theta)\le0$, for otherwise $h_i$, and with it $F_i(\theta_i)$, would
increase just after $t_\Theta$. Since $\sin\varphi>0$ at $t_\Theta$, \eqref{eq:jac} gives $\rho\ge r_j$,
and \eqref{eq:rho} gives $\cos\varphi\ge-p/2$ with $p=p_i(t_\Theta)\le1$; thus
$\varphi\le\arccos(-p/2)$.

At $t_\Theta$, \cref{lem:match}(b) with $y=\alpha_ip$ gives $\varphi=\theta_i+\arcsin(\alpha_ip\sin\theta_i)$,
and the mean value theorem in $p$ gives
\[
  \Theta-\varphi=\arcsin(\alpha_i\sin\theta_i)-\arcsin(\alpha_ip\sin\theta_i)
  \le(1-p)\frac{\alpha_i}{\sqrt{1-\alpha_i^2}}\le\frac{1-p}2 .
\]
Hence $\Theta(t_\Theta)\le\arccos(-p/2)+(1-p)/2$. The right-hand side is nondecreasing in
$p\in[0,1]$, since its derivative is $\tfrac12(1-p^2/4)^{-1/2}-\tfrac12\ge0$, and equals $2\pi/3$ at
$p=1$. Thus $\Theta(t_\Theta)\le2\pi/3$. Together with \cref{lem:match}(c) this proves $0\le\varphi\le\Theta\le2\pi/3$.
Then \eqref{eq:rho} and $\cos\varphi\ge-1/2$ give $\rho^2\ge r_A^2+r_C^2-r_Ar_C=(d-D/2)^2+\tfrac34D^2$.
\end{proof}

\subsection{Force and speed}\label{subsec:force}

\begin{lemma}\label[lemma]{lem:force}
On $[0,b]$,
\[
  |f_i|\le\frac{1.2\,m_j}{r_j^2}\le\frac{1.2\,m_j}{d^2},\qquad
  m_A|\dot u_A|^2+m_C|\dot u_C|^2\le\frac{2.1\,m}d .
\]
\end{lemma}

\begin{proof}
Put $\lambda=\rho/r_j$ and $p=p_i$. Writing $u_j=r_jz_1$ and $u_i=r_jz_2$ with $|z_1|=1$ and
$|z_2|=p$, we have $|z_1-z_2|=\lambda$ and $(z_1-z_2)\cdot z_1=(1-p^2+\lambda^2)/2$, so
\[
  \frac{r_j^4|f_i|^2}{m_j^2}=|K(z_1-z_2)-K(z_1)|^2
  =1+\frac1{\lambda^4}-\frac{1-p^2+\lambda^2}{\lambda^3}
  =1+\frac{1-\lambda(1+\lambda^2-p^2)}{\lambda^4}.
\]
By \cref{lem:anglebound}, $\lambda^2\ge p^2-p+1=(p-\tfrac12)^2+\tfrac34$. Hence $\lambda\ge\sqrt3/2>5/6$,
$\lambda^2-p^2\ge1-p$, and $\lambda(p-\tfrac12)\le\tfrac12(\lambda^2+(p-\tfrac12)^2)\le\lambda^2-\tfrac38$.
Therefore
\[
  1-\lambda(1+\lambda^2-p^2)\le1-\lambda(2-p)=1-\tfrac32\lambda+\lambda(p-\tfrac12)
  \le\lambda^2-\tfrac32\lambda+\tfrac58\le\lambda^2-\tfrac58\le\tfrac25\lambda^4,
\]
where the last two steps use $\lambda\ge5/6$ and $(\lambda^2-\tfrac54)^2\ge0$. Thus
$r_j^4|f_i|^2\le1.4\,m_j^2<(1.2\,m_j)^2$. For the second bound, \eqref{eq:energy},
$\rho\ge\tfrac{\sqrt3}2d$ and $m_Am_C\le m^2/4$ give
$m_A|\dot u_A|^2+m_C|\dot u_C|^2\le2M\big(m+m^2/(2\sqrt3)\big)/d\le2.03\,m/d$, which is at most
$2.1\,m/d$.
\end{proof}

\subsection{The nearer body and a weighted angular momentum}\label{subsec:momentum}

\begin{lemma}\label[lemma]{lem:pieces}
There are $0=b_0<b_1<\dots<b_N=b$ and labels $i_1,\dots,i_N\in\{A,C\}$ such that
$r_{i_l}=d$ on $[b_{l-1},b_l]$ for each $l$.
\end{lemma}

\begin{proof}
Let $X=(u_A,\dot u_A,u_C,\dot u_C)\in\R^8$. By \eqref{eq:force}, $\dot X=\Phi(X)$, where the components of
$\Phi$ are polynomials in the components of $X$ and in $r_A^{-1}$, $r_C^{-1}$, $\rho^{-1}$. Each of
these is $(x^2+y^2)^{-1/2}$ for two real linear functions $x$, $y$ of $X$ with $x^2+y^2>0$ along the
solution. Replacing the real coordinates by complex ones and using the principal branch of the
square root, $\Phi$ extends to a holomorphic field on an open subset of $\C^8$ containing
$X(\mathcal J)$, where $\mathcal J$ is a compact interval in the domain of $q$ whose interior contains
$[0,b]$. By \cref{lem:ode}(b), $X$ is real-analytic on $\mathcal J$, and so is the polynomial
$r_A^2-r_C^2$ in $X$. If it vanishes
identically, take $N=1$ and $i_1=A$. Otherwise it has finitely many zeros in $[0,b]$, and its
sign is constant between consecutive zeros.
\end{proof}

We fix such a partition. The intervals $[b_{l-1},b_l]$ are the \emph{pieces}, and $i_l$ is the
\emph{nearer label} on the $l$-th piece. On each piece $d=r_{i_l}$ is smooth, and by
\cref{lem:match}(c), $\Theta=F_{i_l}(\theta_{i_l})$ there. Define
\[
  \gamma_i=1+m_i\big(1+\cos F_i(\theta_i)\big),\qquad P_i=\frac{m\,h_i}{m_j\gamma_i},
\]
and let $P(t)=P_{i_l}(t)$ for $t\in[b_{l-1},b_l)$, $P(b)=P_{i_N}(b)$, and
$P(t^-)=P_{i_l}(t)$ for $t\in(b_{l-1},b_l]$. Thus $P$ is right-continuous with left limits
$P(t^-)$, and $P(t^-)=P(t)$ except possibly at the points $b_l$. Since $\gamma_i\ge1$, $P_i$ has the
sign of $h_i$. On a closed piece with label $i$, we take endpoint derivatives from within
the piece, using the smooth branches $r_i$, $F_i(\theta_i)$ and $P_i$. At the right endpoint
$t$ the branch value is $P_i(t)=P(t^-)$.

\begin{lemma}[Jumps]\label[lemma]{lem:jumps}
For $0<l<N$, $P(b_l)\ge P(b_l^-)$.
\end{lemma}

\begin{proof}
If $i_l=i_{l+1}$ there is nothing to prove. Otherwise $r_A=r_C=d$ at $b_l$, and by
\cref{lem:match}(c) $F_A(\theta_A)=F_C(\theta_C)=\varphi$ there, so $\gamma_i=1+m_i(1+\cos\varphi)$. Write
$u_A=-r_A\ee^{\ii\psi_A}$, $u_C=r_C\ee^{\ii\psi_C}$ as in the proof of \cref{lem:jacobi}, so that
$\dot u_A=-(\dot r_A+\ii r_A\dot\psi_A)\ee^{\ii\psi_A}$, $\dot u_C=(\dot r_C+\ii r_C\dot\psi_C)\ee^{\ii\psi_C}$,
$h_A=-r_A^2\dot\psi_A$ and $h_C=r_C^2\dot\psi_C$. Then
\[
  u_C\times\dot u_A=-r_Ar_C\dot\psi_A\cos\varphi+r_C\dot r_A\sin\varphi,\qquad
  u_A\times\dot u_C=-r_Ar_C\dot\psi_C\cos\varphi-r_A\dot r_C\sin\varphi,
\]
and with $u_C\times\dot u_C=h_C$, $u_A\times\dot u_A=-h_A$ and $r_A=r_C=d$ we get
\[
  (u_C-u_A)\times(\dot u_C-\dot u_A)=(h_C-h_A)(1+\cos\varphi)+d\,(\dot r_C-\dot r_A)\sin\varphi .
\]
Inserting this into \eqref{eq:angmom} with $J=0$ yields
\[
  -m_A\gamma_C h_A+m_C\gamma_A h_C+m_Am_C\,d\,(\dot r_C-\dot r_A)\sin\varphi=0,
\]
and hence
\[
  P_C-P_A=\frac{m\,d\,(\dot r_A-\dot r_C)\sin\varphi}{\gamma_A\gamma_C}.
\]
If $i_l=A$ and $i_{l+1}=C$, then $r_C-r_A$ is nonnegative before $b_l$ and nonpositive after it,
so $\dot r_A\ge\dot r_C$ at $b_l$, and $P(b_l)-P(b_l^-)=P_C-P_A\ge0$ since $\sin\varphi\ge0$. The case
$i_l=C$, $i_{l+1}=A$ is symmetric.
\end{proof}

\begin{lemma}[First zero]\label[lemma]{lem:firstzero}
There is $T\in(0,b)$ such that $P(t)>0$ for $t\in[0,T)$, $P(t^-)>0$ for $t\in(0,T)$, and
$P(T^-)=0$. On $[0,T]$, $\Theta$ is continuous and nondecreasing, $\Theta(0)=0$, and $\Theta(t)>0$
for $t>0$. On each piece, $h_{i_l}\ge0$ on $[b_{l-1},b_l]\cap[0,T]$.
\end{lemma}

\begin{proof}
By \cref{lem:jacobi}(c), $P(0)=P_{i_1}(0)>0$ and $P_{i_N}(b)<0$. If $P_{i_l}$ has no zero on its
piece and $P_{i_l}(b_{l-1})>0$, then $P_{i_l}(b_l)>0$, and $P_{i_{l+1}}(b_l)>0$ by \cref{lem:jumps}.
Hence there is a first piece on which $P_{i_l}$ has a zero; let $T$ be its first zero there. Then
$T>b_{l-1}$ because $P_{i_l}(b_{l-1})>0$, and $T<b$ because $P_{i_N}(b)\neq0$. The sign statements
follow, and $h_{i_l}\ge0$ on the parts of the pieces in $[0,T]$, with $h_{i_l}>0$ on $[0,T)$. On each
piece $\dot\Theta=F_{i_l}'(\theta_{i_l})\chi_{i_l}h_{i_l}$ by \eqref{eq:jac}, which is positive on $[0,T)$;
since $\Theta$ is continuous and $\Theta(0)=0$, the remaining statements follow.
\end{proof}

\begin{lemma}[Estimates on a piece]\label[lemma]{lem:piece}
Let $i=i_l$ be the nearer label on a piece, with partner $j$. On $[b_{l-1},b_l]\cap[0,T]$:
\begin{enumerate}[label=(\alph*)]
\item $0\le h_i\le P_i$;
\item $(1-m)\,h_i/d^2\le\dot\Theta\le2P_i/d^2$;
\item $\dot P_i\ge-m\,d\sin\varphi/D^2\ge-(m/d)\min(1,\Theta)$;
\item $\ddot d=-\mu_i/d^2+h_i^2/d^3+(u_i/d)\cdot f_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Here $r_i=d$, $r_j=D$ and $h_i\ge0$.
(a) $m_j\gamma_i\le m_j(1+2m_i)\le m_j+m_i=m$, since $2m_j\le1$; hence $P_i\ge h_i$.
(b) By \cref{lem:match}(a), $\dot\Theta=F_i'(\theta_i)\chi_ih_i$ with $1-m\le F_i'\le1+m$, and
$\chi_i\ge1/d^2$. Moreover $|Y_i|\ge r_j-\alpha_ir_i\ge(1-\alpha_i)D=D/\mu_i$, so
$\chi_i\le(1+\kappa_i\mu_i^2)/d^2=(1+m_iM/m_j)/d^2$. Using $h_i=m_j\gamma_iP_i/m$,
$m_j+m_iM=m(1+m_i)$ and $\gamma_i\le1+2m$, we get $\dot\Theta\le(1+m)^2(1+2m)P_i/d^2\le2P_i/d^2$.
(c) $\dot P_i=(m/m_j)\big(\dot h_i/\gamma_i-h_i\dot\gamma_i/\gamma_i^2\big)$ and
$\dot\gamma_i=-m_i\sin\Theta\,F_i'(\theta_i)\chi_ih_i\le0$, because $0\le\Theta\le2\pi/3$. By
\eqref{eq:jac}, $\dot h_i\ge-m_j\,d\,D\sin\varphi\,D^{-3}$, and $\gamma_i\ge1$. Hence
$\dot P_i\ge-m\,d\sin\varphi/D^2$, and $d/D^2\le1/d$, $\sin\varphi\le\min(1,\varphi)\le\min(1,\Theta)$.
(d) For $r=|u|$ one has $\ddot r=(|\dot u|^2-\dot r^2)/r+u\cdot\ddot u/r$ and $|\dot u|^2-\dot r^2=(u\times\dot u)^2/r^2$;
insert \eqref{eq:force}.
\end{proof}

\subsection{A radial clock}\label{subsec:clock}

\begin{lemma}\label[lemma]{lem:clock}
Let $g$ be a positive continuous function on $[t',t'']$. Suppose that $[t',t'']$ is the union of
finitely many consecutive closed intervals, on each of which $g$ is $C^2$ with
$\ddot g\le-1/(2g^2)$, and that $\dot g(\varsigma^+)\le\dot g(\varsigma^-)$ at each common endpoint
$\varsigma$ of two consecutive intervals. Put $S(t)=\int_{t'}^tg^{-2}\dd\tau$.
\begin{enumerate}[label=(\alph*)]
\item If $\dot g(t'^+)\le0$, then $g(t)S(t)^2\le4$ for $t\in[t',t'']$, and
  $\int_{t'}^{t''}g^{-1}\dd t\le\pi\sqrt{g(t')}$.
\item If $\dot g(t''^-)\ge0$, then $\int_{t'}^{t''}g^{-1}\dd t\le\pi\sqrt{g(t'')}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Regard $\Psi=1/g$ as a function of $S$, which increases strictly and continuously with $t$. On
each of the intervals, $\Psi_S=-\dot g$ and $\Psi_{SS}=-g^2\ddot g\ge1/2$, and at each common endpoint
$\varsigma$ the derivative $\Psi_S$ jumps by $-(\dot g(\varsigma^+)-\dot g(\varsigma^-))\ge0$. Since $\Psi_S\ge0$
at $S=0$, we get $\Psi_S\ge S/2$ and $\Psi\ge1/g(t')+S^2/4$. In particular $gS^2\le4$, and
\[
  \int_{t'}^{t''}\frac{\dd t}{g}=\int g\dd S=\int\frac{\dd S}{\Psi}
  \le\int_0^\infty\frac{\dd S}{1/g(t')+S^2/4}=\pi\sqrt{g(t')} .
\]
(b) The function $\tilde g(t)=g(t'+t''-t)$ satisfies the hypotheses of (a). Indeed, on the
reflected intervals $\ddot{\tilde g}\le-1/(2\tilde g^2)$; at a reflected common endpoint
$\tilde\varsigma=t'+t''-\varsigma$ the inequality $\dot g(\varsigma^+)\le\dot g(\varsigma^-)$ becomes
$\dot{\tilde g}(\tilde\varsigma^+)=-\dot g(\varsigma^-)\le-\dot g(\varsigma^+)=\dot{\tilde g}(\tilde\varsigma^-)$, so the
derivative jumps remain downward under the reversal of time; and $\dot{\tilde g}(t'^+)=-\dot g(t''^-)\le0$.
\end{proof}

We say that the momentum is \emph{small} on an interval $[t',t'']\subseteq[0,T]$ if
$P(t)\le\sqrt{d(t)}/2$ for $t\in[t',t'')$ and $P(t^-)\le\sqrt{d(t)}/2$ for $t\in(t',t'']$. Intersections
of $[t',t'']$ with the pieces that reduce to a point are discarded. On each remaining intersection
$h_{i_l}\le P_{i_l}\le\sqrt d/2$, at its right end by the left limit, and \cref{lem:piece}(d) and
\cref{lem:force} give
\begin{equation}\label{eq:concave}
  \ddot d\le\frac{-1+1/4+1.2m}{d^2}\le-\frac1{2d^2}.
\end{equation}
Together with \cref{lem:min}, \cref{lem:clock} applies to $g=d$ on $[t',t'']$, the intervals being
the remaining intersections of $[t',t'']$ with the pieces.

\subsection{A large excursion}\label{subsec:window}

\begin{proposition}\label[proposition]{prop:window}
There are $0\le t_m<t_e\le T$ such that, with $d_0=d(t_m)$,
\begin{enumerate}[label=(\roman*)]
\item $\dot d(t_m^+)=0$, and $d\ge d_0$ on $[t_m,t_e]$;
\item $\max_{[t_m,t_e]}d\ge63\,d_0$;
\item $P(t_e^-)\le\sqrt{d_0}/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: the momentum is not small on $[0,T]$.} Suppose it is. Since $\dot d(0^+)\le0$,
\cref{lem:clock}(a) on $[0,T]$ gives $dS^2\le4$ with $S(t)=\int_0^td^{-2}\dd\tau$. Put
$G=SP-\Theta/4$, regarded as a function of $S$. On each piece, \cref{lem:piece}(b),(c) give
$\Theta_S=d^2\dot\Theta\le2P$ and $P_S=d^2\dot P\ge-m\,\Theta d$, hence
\[
  G_S-\frac{G}{2S}=P+SP_S-\frac{\Theta_S}4-\frac P2+\frac{\Theta}{8S}
  \ge\Big(\frac18-mS^2d\Big)\frac{\Theta}{S}\ge\Big(\frac18-4m\Big)\frac\Theta S>0
\]
for $S>0$. Thus $G/\sqrt S$ is strictly increasing on each piece, and it does not decrease at the
points $b_l$, where $P$ jumps upwards and $S$, $\Theta$ are continuous. Each $P_{i_l}$ is continuous on
the closed piece $[b_{l-1},b_l]$, so $\bar P=\max_l\max_{[b_{l-1},b_l]}|P_{i_l}|$ bounds $P$ and $P(t^-)$ on $[0,T]$; since $\Theta(0)=0$ and $\Theta_S\le2P$, $\Theta\le2\bar PS$, so
$|G|/\sqrt S\le\tfrac32\bar P\sqrt S\to0$ as $t\to0^+$. Hence $S(T)P(T^-)-\Theta(T)/4>0$. But
$P(T^-)=0$ and $\Theta(T)>0$, a contradiction.

\emph{Step 2: the last large momentum.} By Step~1, and since $P(t^-)\le P(t)$ and $P(T^-)=0$, the set
$\mathcal E=\{t\in[0,T):P(t)\ge\sqrt{d(t)}/2\}$ is nonempty. The function $P$ is upper
semicontinuous on $[0,T)$, being right-continuous with upward jumps, and $\sqrt d$ is continuous,
so $\mathcal E$ is closed in $[0,T)$. As $t\to T^-$, $P(t)\to P(T^-)=0$, so $\mathcal E$ is contained
in $[0,T']$ for some $T'<T$ and has a largest element $s$. By right continuity, $P(s)\le\sqrt{d(s)}/2$,
so $P(s)=\sqrt{d(s)}/2$, and the momentum is small on $[s,T]$.

\emph{Step 3: the peak.} By \cref{lem:piece}(c) and \cref{lem:jumps},
\[
  \tfrac12\sqrt{d(s)}=P(s)-P(T^-)\le m\int_s^T\frac{\dd t}{d}.
\]
Let $t_*\in[s,T]$ be a point where $d$ attains its maximum $d_*$ on $[s,T]$. If $t_*<T$, then
$\dot d(t_*^+)\le0$, and \cref{lem:clock}(a) on $[t_*,T]$ gives $\int_{t_*}^Td^{-1}\le\pi\sqrt{d_*}$.
If $t_*>s$, then $\dot d(t_*^-)\ge0$, and \cref{lem:clock}(b) on $[s,t_*]$ gives
$\int_s^{t_*}d^{-1}\le\pi\sqrt{d_*}$; here the momentum is small on $[s,t_*]$, including the point
$s$, where $P=\sqrt d/2$. Hence $\tfrac12\sqrt{d(s)}\le2\pi m\sqrt{d_*}$, and
\[
  \frac{d_*}{d(s)}\ge\frac1{(4\pi m)^2}\ge\Big(\frac{25}{\pi}\Big)^2>63 .
\]

\emph{Step 4: the window.} Let $t_m\in[0,t_*]$ be a point where $d$ attains its minimum
$d_0$ on $[0,t_*]$. Since $d_0\le d(s)<d_*$, we have $t_m<t_*$, so $d\ge d_0$ just to the right of
$t_m$ and $\dot d(t_m^+)\ge0$. If $t_m=0$, then $\dot d(t_m^+)\le0$ by assumption. If $t_m>0$, then
$d\ge d_0$ on $[0,t_m]$ gives $\dot d(t_m^-)\le0$, and $\dot d(t_m^+)\le\dot d(t_m^-)$ by \cref{lem:min}.
Hence $\dot d(t_m^+)=0$. If $d>d_0$ on $(t_*,T]$, let $t_e=T$; otherwise let $t_e$ be the first
point of $(t_*,T]$ with $d(t_e)=d_0$, which exists because $d(t_*)>d_0$. Then $d\ge d_0$ on
$[t_m,t_*]$ by the choice of $t_m$, and on $[t_*,t_e]$ by the choice of $t_e$, which proves (i);
(ii) holds because $t_*\in[t_m,t_e]$ and $d_*\ge63\,d(s)\ge63\,d_0$. For (iii), if $t_e=T$ then
$P(t_e^-)=0$; otherwise $t_e\in(s,T)$, and the smallness of the momentum on $[s,T]$ gives
$P(t_e^-)\le\sqrt{d(t_e)}/2=\sqrt{d_0}/2$.
\end{proof}

\paragraph{Change of units.} In terms of the original times set
\[
  \ell=1/d_0,\qquad L=\ell^{3/2}(t_e-t_m),\qquad \widehat T=\ell^{3/2}(T-t_m).
\]
By \cref{lem:sym}(iii),(iv), $\widehat q(\tau)=\ell\,q(t_m+\ell^{-3/2}\tau)$ is a solution with
$J=0$ and $H\le0$. The intervals $[t_m,t_e]$ and $[t_m,T]$ become $[0,L]$ and $[0,\widehat T]$,
respectively. The angles $\varphi$, $\theta_i$, $\Theta$ are unchanged. Distances are multiplied
by $\ell$, velocities by $\ell^{-1/2}$, and $h_i$, $P_i$, $P$ by $\ell^{1/2}$. In particular,
$\widehat P(L^-)=\ell^{1/2}P(t_e^-)\le\ell^{1/2}\sqrt{d_0}/2=1/2$.
We now drop the hats and write $t$ for the rescaled time, with the piece endpoints $b_l$
transformed in the same way. The preceding lemma gives
\begin{equation}\label{eq:window}
  d(0)=1,\quad \dot d(0^+)=0,\quad d\ge1\text{ on }[0,L],\quad \max_{[0,L]}d\ge63,\quad
  P(L^-)\le\tfrac12 .
\end{equation}
The bounds of \cref{lem:anglebound,lem:force,lem:piece} hold on the rescaled pieces
restricted to $[0,L]$. In particular $\sin\varphi\ge0$ and $0\le\Theta\le2\pi/3$ there, and $P>0$ on $[0,L)$ by \cref{lem:firstzero}.

\subsection{The initial speed and the impulse}\label{subsec:impulse}

Let $i$ be the nearer label of the piece $[b_{l-1},b_l]$ with $b_{l-1}\le0<b_l$, and $j$ its
partner. For the rest of the proof we follow this label on all of $[0,L]$, also at times when
$j$ is nearer, and write
\[
  u=u_i,\quad r=r_i,\quad R=r_j,\quad h=h_i,\quad f=f_i,\quad \mu=\mu_i .
\]
The quantities $d$, $\Theta$ and $P$ still refer to the nearer body.

\begin{lemma}\label[lemma]{lem:start}
$r(0)=1$, $\dot r(0)=0$, and $V=h(0)=|\dot u(0)|$ satisfies $P(0)\ge V$ and $V^2\ge1-1.2m$.
\end{lemma}

\begin{proof}
On $[0,\min(b_l,L)]$ we have $r=d\ge1$, so $r(0)=1$ and $\dot r(0)=\dot d(0^+)=0$; hence
$\ddot r(0)\ge0$.
Since $h\ge0$ there and $|\dot u|^2=\dot r^2+h^2/r^2$, $h(0)=|\dot u(0)|$, and $P(0)=P_i(0)\ge V$ by
\cref{lem:piece}(a). By \cref{lem:piece}(d) and \cref{lem:force},
$0\le\ddot r(0)\le-\mu+V^2+1.2m$, and $\mu\ge1$.
\end{proof}

Put
\[
  W=\max(V,\tfrac32),\quad \beta=\frac{m_j}m,\quad E=\int_0^L|f|\dd t,\quad
  \Lambda=\int_0^L\frac{\dd t}{d^2},\quad Z=\Big(|\dot u|^2+2\mu\big(1-\tfrac1r\big)\Big)^{1/2}.
\]
Here $Z$ is well defined and $Z\ge|\dot u|$, because $r\ge d\ge1$ on $[0,L]$.

\begin{lemma}[Impulse]\label[lemma]{lem:impulse}
On $[0,L]$, $|Z-V|\le E$, and $E\le0.04\,W$.
\end{lemma}

\begin{proof}
By \eqref{eq:force}, $(Z^2)\dot{}=2\dot u\cdot\ddot u+2\mu\dot r/r^2=2\dot u\cdot f$, and $Z(0)=V$. For
$\iota>0$ the derivative of $(Z^2+\iota^2)^{1/2}$ is bounded in absolute value by $|f|$, because
$|\dot u|\le Z$; integrating and letting $\iota\to0$ gives $|Z-V|\le E$, so $|\dot u|\le Z\le W+E$.
For the partner, \cref{lem:force} gives $m_j|\dot u_j|^2\le2.1m/d$, hence
$\beta^2|\dot u_j|^2\le2.1\beta/d\le2.1$ and $\beta|\dot u_j|\le3/2$, since $d\ge1$ and $\beta\le1$. Thus $\beta|\dot u_k|\le W+E$ for both labels $k$.

On a piece with nearer label $k$, $h_k\le d|\dot u_k|$, so \cref{lem:piece}(b) gives
$\beta h_k^2/d^3\le\beta|\dot u_k|h_k/d^2\le(W+E)\dot\Theta/(1-m)$. With \cref{lem:piece}(d),
$\mu_k\ge1$ and $|f_k|\le1.2m/d^2$,
\[
  \beta\ddot d\le-\frac{(1-1.2m)\beta}{d^2}+\frac{W+E}{1-m}\dot\Theta .
\]
Integrate over the pieces of $[0,L]$. The derivative of $d$ starts at $\dot d(0^+)=0$, its
jumps are nonpositive by \cref{lem:min}, and $\beta\dot d(L^-)\ge-\beta|\dot u_k(L)|\ge-(W+E)$ for the
nearer label $k$ at $L^-$. Since $\Theta$ is continuous with $0\le\Theta\le2\pi/3$,
\[
  (1-1.2m)\beta\Lambda\le(W+E)\Big(1+\frac{2\pi/3}{1-m}\Big),\qquad\text{so}\qquad
  \beta\Lambda\le\frac{1+2.116}{0.988}(W+E)\le3.2(W+E).
\]
Finally $|f|\le1.2m_j/R^2\le1.2m_j/d^2$, so $E\le1.2\,m_j\Lambda=1.2\,m\beta\Lambda\le0.0384(W+E)$, and
$E\le(0.0384/0.9616)W<0.04W$.
\end{proof}

\subsection{The speed bound}\label{subsec:speed}

\begin{lemma}\label[lemma]{lem:speed}
$V^2>2.27$. In particular $W=V$ and $E\le0.04V$.
\end{lemma}

\begin{proof}
Since $r\ge d$, $r(0)=1$ and $\max_{[0,L]}d\ge63$, there is a first time $t_f\in(0,L]$ with $r(t_f)=16$,
and $r\le16$ on $[0,t_f]$.

\emph{The angular momentum stays positive.} On $[0,t_f]$, $|\dot h|=|u\times f|\le16|f|$, so
$|h-V|\le16E\le0.64W$. If $W=V$, this gives $h\ge0.36V>0$; if $W=3/2$, it gives
$h\ge V-0.96>0$, since $V\ge\sqrt{0.988}$ by \cref{lem:start}. Hence $h>0$ on $[0,t_f]$.

\emph{Swept angle.} Let $\hat e=u/r$, and let $\hat e^\perp$ be $\hat e$ turned by $-\pi/2$ if $i=A$ and by
$+\pi/2$ if $i=C$. Then $\dot{\hat e}=\dot\sigma\,\hat e^\perp$ and $\dot u=\dot r\,\hat e+(h/r)\hat e^\perp$, with
$\sigma(t)=\int_0^th\,r^{-2}\dd\tau$. Since $h>0$ and $\chi_i\ge1/r^2$, \eqref{eq:jac} gives
$0\le\sigma(t)\le\theta_i(t)-\theta_i(0)\le2\pi/3$ for $t\in[0,t_f]$, because $0\le\theta_i\le\varphi\le2\pi/3$.

\emph{Bounded gain of angular momentum.} If $\dot h>0$ at some time, then $\sin\varphi>0$ and
$\rho<R$ by \eqref{eq:jac}; this uses $\sin\varphi\ge0$ on $[0,L]$. By \cref{lem:anglebound},
$R^2>\rho^2\ge r^2+R^2-rR$, hence $r<R$, so $R=D$ and $\rho\ge\tfrac{\sqrt3}2R$. Then
\[
  \dot h\le m_jrR\big((4/3)^{3/2}-1\big)R^{-3}\le0.55\,m_j\,r/R^2\le0.55\,m_j/r
  \qquad\text{wherever }\dot h>0 .
\]
Where $\dot h\le0$ we have $(h^2)\dot{}\le0$, since $h>0$. Consequently
$(h^2)\dot{}\le1.1\,m_jh/r=1.1\,m_jr\dot\sigma\le17.6\,m_j\dot\sigma$ on $[0,t_f]$, and with
$Q=\max\big(W,\max_{[0,t_f]}h\big)$,
\[
  Q^2\le W^2+17.6\,m_j\cdot\frac{2\pi}3\le W^2+0.369\le\Big(\frac{13}{12}W\Big)^2,
\]
because $\big((13/12)^2-1\big)W^2\ge0.1736\cdot2.25>0.39$.

\emph{Projection on the final tangent.} Let $\sigma_f=\sigma(t_f)$. For $t\in[0,t_f]$,
$-\hat e(t)\cdot\hat e^\perp(t_f)=\sin(\sigma_f-\sigma(t))\ge0$, since $0\le\sigma_f-\sigma(t)\le2\pi/3$.
Projecting \eqref{eq:force} on $\hat e^\perp(t_f)$ and integrating, with $\dot u(0)=V\hat e^\perp(0)$,
$\mu\ge1$ and $r^{-2}=\dot\sigma/h\ge\dot\sigma/Q$, we obtain
\[
  \frac Q{16}\ge\frac{h(t_f)}{r(t_f)}=\dot u(t_f)\cdot\hat e^\perp(t_f)
  \ge V\cos\sigma_f+\int_0^{t_f}\frac{\sin(\sigma_f-\sigma)}{r^2}\dd t-E
  \ge V\cos\sigma_f+\frac{1-\cos\sigma_f}{Q}-E .
\]
The right-hand side equals $1/Q+(V-1/Q)\cos\sigma_f-E$. Since $V\ge\sqrt{0.988}>2/3\ge1/Q$ and
$\cos\sigma_f\ge-1/2$, it is at least $3/(2Q)-V/2-E\ge3/(2Q)-W/2-E$. Using $Q\le13W/12$ and
$E\le0.04W$,
\[
  \frac{3}{2\cdot\frac{13}{12}W}\le\frac3{2Q}\le\frac W2+\frac{Q}{16}+E
  \le\Big(\frac12+\frac{13}{192}+0.04\Big)W,
\]
so that
\[
  W^2\ge\frac{3}{\frac{13}6\big(\frac12+\frac{13}{192}+0.04\big)}>2.278 .
\]
As $W^2>9/4$, $W=V$, and $V^2>2.27$.
\end{proof}

\subsection{Escape and the total torque}\label{subsec:escape}

\begin{lemma}\label[lemma]{lem:escape}
On $[0,L]$, $r\ge t/5$ and $|\dot R|\le2/\sqrt R$.
\end{lemma}

\begin{proof}
By \eqref{eq:force}, $\tfrac12(r^2)\ddot{}=|\dot u|^2+u\cdot\ddot u=Z^2-2\mu+\mu/r+u\cdot f$. Integrating
twice from $r(0)=1$, $\dot r(0)=0$, and writing $Z^2(\tau)=V^2+\int_0^\tau2\dot u\cdot f$, we obtain
\[
  r^2(t)=1+(V^2-2\mu)t^2+2\int_0^t(t-\tau)\frac{\mu}{r}\dd\tau
  +2\int_0^t(t-\tau)\big[u(\tau)+(t-\tau)\dot u(\tau)\big]\cdot f(\tau)\dd\tau .
\]
Since $|\dot u|\le Z\le V+E$, we have $|u(\tau)|=r(\tau)\le1+(V+E)\tau$, and hence
$(t-\tau)|u(\tau)|+(t-\tau)^2|\dot u(\tau)|\le(t-\tau)\big(1+(V+E)t\big)\le t\big(1+(V+E)t\big)$. Dropping
the nonnegative third term,
\[
  r^2(t)\ge1+(V^2-2\mu)t^2-2tE\big(1+(V+E)t\big).
\]
With $\zeta=Vt$, $E\le0.04V$, $\mu\le1.01$ and $V^2>2.27$ (\cref{lem:speed}),
\[
  r^2\ge1-0.08\zeta+\Big(1-\frac{2.02}{2.27}-0.0832\Big)\zeta^2\ge1-0.08\zeta+0.026\zeta^2
  \ge\frac{\zeta^2}{50}\ge\frac{t^2}{25},
\]
where the third inequality holds because $0.08^2<4\cdot0.006$. Hence $r\ge t/5$.

For the partner, $Z\ge V-E\ge0.96V$ gives $Z^2-2\mu\ge0.9216\cdot2.27-2.02>0.02\ge2m_j/r$. Write
$m_i|\dot u|^2=m_i\big(2\mu/r+Z^2-2\mu\big)$ in \eqref{eq:energy}; since $2Mm_i/r-2\mu m_i/r=2m_im_j/r$,
\[
  m_j|\dot u_j|^2\le2Mm_j\Big(\frac1R+\frac{m_i}\rho\Big)+m_i\Big(\frac{2m_j}r-(Z^2-2\mu)\Big)
  \le2Mm_j\Big(\frac1R+\frac{m_i}\rho\Big).
\]
Dividing by $m_j$ and using $\rho\ge\tfrac{\sqrt3}2D\ge\tfrac{\sqrt3}2R$ gives
$\dot R^2\le|\dot u_j|^2\le2.02\,(1+0.012)/R<4/R$.
\end{proof}

\begin{proof}[Conclusion of the proof of \cref{thm:onesided}]
Let $R_0=R(0)\ge d(0)=1$. Since $R\ge d\ge1$, \cref{lem:escape} gives $|\dot R|\le2$ and
$(R^{3/2})\dot{}\le3$, so $R\ge R_0-2t$ and $R^{3/2}\le R_0^{3/2}+3t$. Put $\xi=1+10t/R_0$. Then
\[
  R^{3/2}\le R_0^{3/2}+3t\le R_0^{3/2}\xi,\qquad R_0\xi=R_0+10t\le R+12t\le61D,
\]
because $R\le D$ and $t\le5r\le5D$. Since $d\le\min(D,R)$,
\[
  \frac d{D^2}\le\min\Big(\frac1D,\frac R{D^2}\Big)\le\frac{61}{R_0\xi}\min\big(1,61\,\xi^{-1/3}\big),
\]
and with $\dd t=(R_0/10)\dd\xi$,
\[
  \int_0^L\frac d{D^2}\dd t\le\frac{61}{10}\int_1^\infty\min\big(1,61\,\xi^{-1/3}\big)\frac{\dd\xi}\xi
  =\frac{61}{10}\big(3\log61+3\big)=\frac{183}{10}(1+\log61)<100 .
\]
By \cref{lem:piece}(c) on the pieces of $[0,L]$, \cref{lem:jumps} at the points $b_l$, and
\cref{lem:start,lem:speed},
\[
  P(L^-)\ge P(0)-m\int_0^L\frac d{D^2}\dd t\ge V-100m\ge\sqrt{2.27}-1>\frac12 ,
\]
which contradicts \eqref{eq:window}. Hence $\dot d(0^+)>0$ on every $BB$ interval $[0,b]$, and by time
reversal $\dot d(b^-)<0$.
\end{proof}

\section{ACS Problem 4}\label{sec:acs}

In this section the masses $m_A$, $m_B$, $m_C$ are arbitrary positive numbers.

\begin{lemma}[Transversality]\label[lemma]{lem:transverse}
Let $q$ be a solution on $\Omega$ with $J=0$, and let $t_\circ\in\Omega$ be a syzygy at which
$t\mapsto\area(q(t))$ has derivative zero. Then $q(t)$ is collinear for every $t\in\Omega$.
\end{lemma}

\begin{proof}
At $t_\circ$ the three positions lie on a line, and the centre of mass $0$, an affine combination
of them, lies on it too. Rotations of the plane preserve \eqref{eq:newton}, $J$ and $\area$, so we
may assume that the positions $q_k(t_\circ)$ are real. For real positions the derivative of the
area at $t_\circ$ is
$(q_B-q_A)\Im(\dot q_C-\dot q_A)-(q_C-q_A)\Im(\dot q_B-\dot q_A)$, evaluated at $t_\circ$; it vanishes, and
$q_B\neq q_A$, so $\Im\dot q_k(t_\circ)=\eta_1q_k(t_\circ)+\eta_0$ for some real $\eta_1,\eta_0$. Zero
total momentum gives $M\eta_0=-\eta_1\sum_km_kq_k(t_\circ)=0$, and $J=0$ gives
$0=\sum_km_kq_k\Im\dot q_k=\eta_1\sum_km_kq_k^2$ at $t_\circ$, so $\eta_1=0$ because the positions are
not all zero. Thus all positions and velocities at $t_\circ$ are real. The conjugate solution $\conj q$ has the same data
at $t_\circ$, so $q=\conj q$ on $\Omega$ by uniqueness, and $q$ is collinear throughout.
\end{proof}

Consequently, if a solution with $J=0$ is not collinear at all times, each of its syzygies is
transverse, hence isolated, and every compact subinterval of its domain contains finitely many
syzygies. Its syzygy instants, in temporal order, together with the middle body at each of them,
form its syzygy sequence.

\begin{definition}\label[definition]{def:acs}
Let $q$ be a solution on $\Omega$, in particular collision-free on $\Omega$, with $J=0$ and negative
energy, and let $w$ be a sequence of
letters in $\{A,B,C\}$, indexed by $\Z$ or by $\{1,\dots,n\}$.
\begin{enumerate}[label=(\roman*)]
\item $q$ \emph{realizes the bi-infinite sequence} $w\colon\Z\to\{A,B,C\}$ if $\Omega=\R$ and there is
  a strictly increasing sequence $(t_\nu)_{\nu\in\Z}$ whose values are exactly the syzygies of $q$,
  with $w_\nu$ in the middle of $q(t_\nu)$ for every $\nu$.
\item $q$ \emph{realizes the periodic sequence} $w$ if, in addition, $w$ is periodic and
  $q(t+\varpi)=\mathfrak r\,q(t)$ for all $t$, for some $\varpi>0$ and some $\mathfrak r\in\C$ with
  $|\mathfrak r|=1$.
\item $q$ \emph{realizes the finite sequence} $(w_1,\dots,w_n)$ on a bounded open interval
  $I=(a,b)\subseteq\Omega$, $a<b$, if its syzygies in $I$ are exactly $t_1<\dots<t_n$, with $w_\nu$ in the middle
  of $q(t_\nu)$. It does so \emph{between equilateral triple collisions} if, moreover, both as $t\to a^+$ and as $t\to b^-$,
  all bodies tend to the origin and all ratios of mutual distances tend to $1$.
\end{enumerate}
\end{definition}

Periodicity is required only up to a rotation, and in (iii) the first notion imposes no condition
at the ends of $I$; weaker notions make the following negative statement stronger.

\begin{theorem}[\Cref{cor:B}, precise form]\label{thm:acs}
Let $a,c>0$ and $0<\eps\le1/(100(a+c))$. At the masses $(\eps a,1,\eps c)$, no sequence containing
three consecutive letters $B$ is realized in any of the senses of \cref{def:acs}. Consequently,
for each of the three senses, the statement that every syzygy sequence is realized at every
positive mass triple is false.
\end{theorem}

\begin{proof}
Suppose a solution $q$ on $\Omega$ realizes such a sequence in one of the senses of
\cref{def:acs}, and let $t_-=t_{\nu-1}$, $t_0=t_\nu$, $t_+=t_{\nu+1}$ be the instants carrying three
consecutive letters $B$. They lie in $\Omega$ (in $I$ in case (iii)), so $q$ is defined and
collision-free on the compact interval $[t_-,t_+]$. Every syzygy of $q$ in $(t_-,t_+)$ (which lies
in $I$ in case (iii)) is $t_\mu$ for some index $\mu$, because the realization lists all of them, and
$t_{\nu-1}<t_\mu<t_{\nu+1}$ forces $\mu=\nu$ since the indexing is strictly increasing. Hence
$t_-<t_0<t_+$ are three consecutive syzygies with $B$ in the middle, which \cref{thm:A} excludes.

For the last sentence take $a=c=1$, $\eps=1/200$, and the constant sequence $B$, bi-infinite in
cases (i) and (ii) and of length three in case (iii).
\end{proof}

\section{Words of length two}\label{sec:two}

In this section the masses $m_A$, $m_B$, $m_C$ are arbitrary positive numbers, and we prove
\cref{thm:C}. We use $u_A=q_A-q_B$, $r_A=|u_A|$, $r_C=|q_C-q_B|$ and $\rho=|q_A-q_C|$ as in
\cref{subsec:relative}; these definitions do not involve the masses.

\subsection{Relabelling}\label{subsec:relabel}

\begin{lemma}\label[lemma]{lem:relabel}
Let $\mathfrak p$ be a permutation of $\{A,B,C\}$, and let $q$ be a solution for the masses
$(m'_A,m'_B,m'_C)$ with $m'_k=m_{\mathfrak p(k)}$. Define $q^{\mathfrak p}$ by $q^{\mathfrak p}_{\mathfrak p(k)}=q_k$. Then $q^{\mathfrak p}$ is a
solution for the masses $(m_A,m_B,m_C)$ with the same energy and angular momentum,
$\area(q^{\mathfrak p})=\pm\area(q)$ with the sign of $\mathfrak p$, and $\mathfrak p(k)$ is in the middle of $q^{\mathfrak p}(t)$
exactly when $k$ is in the middle of $q(t)$. Consequently, if $q$ realizes the word $w_1w_2$ on a
compact interval, then $q^{\mathfrak p}$ realizes $\mathfrak p(w_1)\mathfrak p(w_2)$ on the same interval.
\end{lemma}

\begin{proof}
For every $k$,
$\ddot q^{\mathfrak p}_{\mathfrak p(k)}=\ddot q_k=\sum_{k'\neq k}m_{\mathfrak p(k')}K(q_{k'}-q_k)
=\sum_{k'\neq k}m_{\mathfrak p(k')}K\big(q^{\mathfrak p}_{\mathfrak p(k')}-q^{\mathfrak p}_{\mathfrak p(k)}\big)$, which is \eqref{eq:newton} for
$q^{\mathfrak p}$; the centre of mass, $H$ and $J$ are sums over bodies or pairs of bodies in which each mass
stays attached to its body, so they are unchanged. The function $\area$ is twice the signed area of the
triangle with vertices listed in the order $A,B,C$, so a permutation of the vertices multiplies it
by the sign of the permutation; the set of syzygies, their transversality and the middle bodies
are therefore transported as stated.
\end{proof}

Since \cref{thm:C} concerns every positive mass triple, we may apply \cref{lem:relabel} with the
masses $m'_k=m_{\mathfrak p(k)}$; this reduces \cref{thm:C} to the words $BB$ and $BA$. Indeed, $AB$ follows
from $BA$ with the transposition of $A$ and $B$; a word $kk$ follows from $BB$ with any
permutation sending $B$ to $k$; and a word $kk'$ with $k\neq k'$ follows from $AB$ with a
permutation sending $A$ to $k$ and $B$ to $k'$. These cases cover all nine words.

\subsection{Jacobi coordinates}\label{subsec:jacobi2}

Put
\[
  m_{AB}=m_A+m_B,\qquad \lambda_A=\frac{m_A}{m_{AB}},\qquad \lambda_B=\frac{m_B}{m_{AB}},\qquad
  \hat m_1=\frac{m_Am_B}{m_{AB}},\qquad \hat m_2=\frac{m_C\,m_{AB}}{M},
\]
let $q_{AB}=(m_Aq_A+m_Bq_B)/m_{AB}$ be the centre of mass of $A$ and $B$, and $Y=q_C-q_{AB}$. For a
centred configuration, $m_{AB}q_{AB}+m_Cq_C=0$ gives
\begin{equation}\label{eq:jacpos}
  q_{AB}=-\frac{m_C}MY,\qquad q_A=q_{AB}+\lambda_B u_A,\qquad q_B=q_{AB}-\lambda_A u_A,\qquad
  q_C=q_{AB}+Y,
\end{equation}
so that $Y-\lambda_B u_A=q_C-q_A$ and $Y+\lambda_A u_A=q_C-q_B$ have lengths $\rho$ and $r_C$. Subtracting
and averaging the equations \eqref{eq:newton} gives
\begin{equation}\label{eq:jac2}
\begin{aligned}
  \ddot u_A&=-m_{AB}K(u_A)+m_C\big(K(Y-\lambda_B u_A)-K(Y+\lambda_A u_A)\big),\\
  \ddot Y&=-M\big(\lambda_A K(Y-\lambda_B u_A)+\lambda_B K(Y+\lambda_A u_A)\big).
\end{aligned}
\end{equation}
Conversely, if $(u_A,Y)$ solves \eqref{eq:jac2} and $Y-\lambda_B u_A$, $Y+\lambda_A u_A$, $u_A$ do not
vanish, then \eqref{eq:jacpos} defines a solution of \eqref{eq:newton}, since the remaining
equation expresses that the centre of mass, fixed at the origin, has zero acceleration.

Let $v=(v_A,v_B,v_C)$ and $v'$ be triples in $\C^3$ with $\sum_km_kv_k=\sum_km_kv'_k=0$, and put
$v_u=v_A-v_B$ and $v_Y=v_C-(m_Av_A+m_Bv_B)/m_{AB}$. Writing $v$ and $v'$ as in \eqref{eq:jacpos}
gives
$\sum_km_k\,\conj{v_k}\,v'_k=\hat m_1\conj{v_u}\,v'_u+\hat m_2\conj{v_Y}\,v'_Y$; the mixed terms
cancel because $m_A\lambda_B =m_B\lambda_A$, and $m_A\lambda_B^2+m_B\lambda_A^2=\hat m_1$,
$m_{AB}m_C^2/M^2+m_Cm_{AB}^2/M^2=\hat m_2$. With $(v,v')=(q,\dot q)$ and $(\dot q,\dot q)$ this
yields
\begin{equation}\label{eq:jacHJ}
  J=\hat m_1\,u_A\times\dot u_A+\hat m_2\,Y\times\dot Y,\qquad
  H=\tfrac12\hat m_1|\dot u_A|^2+\tfrac12\hat m_2|\dot Y|^2-U,\qquad
  U=\frac{m_Am_B}{r_A}+\frac{m_Am_C}{\rho}+\frac{m_Bm_C}{r_C}.
\end{equation}

\subsection{The angle from \texorpdfstring{$Y$}{Y} to \texorpdfstring{$u_A$}{u\_A}}\label{subsec:theta2}

On an interval where $Y\neq0$, let $\vartheta$ be a continuous determination of the angle from $Y$
to $u_A$, so that $Y\times u_A=|Y|r_A\sin\vartheta$ and $Y\cdot u_A=|Y|r_A\cos\vartheta$. Put
\[
  \mathcal A=u_A\times\dot u_A,\qquad
  \Gamma=-\cos\vartheta\Big(\frac1{r_A^2}+\frac{\hat m_1}{\hat m_2}\,\frac1{|Y|^2}\Big),\qquad
  \Xi=m_C\,r_A|Y|\big(r_C^{-3}-\rho^{-3}\big).
\]

\begin{lemma}\label[lemma]{lem:theta2}
Let $q$ be a solution with $J=0$ on an interval where $Y\neq0$.
\begin{enumerate}[label=(\alph*)]
\item $\area(q)=|Y|r_A\sin\vartheta$, and
  \begin{equation}\label{eq:test}
    (\sin\vartheta)\dot{}=-\Gamma\mathcal A,\qquad \dot{\mathcal A}=\Xi\sin\vartheta .
  \end{equation}
\item At a zero $t$ of $\sin\vartheta$, the syzygy $t$ is transverse exactly when
  $(\sin\vartheta)\dot{}(t)\neq0$. If $\cos\vartheta(t)=-1$ and $|Y|>\lambda_A r_A$ at $t$, then $B$ is in
  the middle of $q(t)$; if $\cos\vartheta(t)=1$ and $|Y|>\lambda_B r_A$ at $t$, then $A$ is in the
  middle of $q(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:jacpos}, $\area(q)=(q_B-q_A)\times(q_C-q_A)=(-u_A)\times(Y-\lambda_B u_A)=Y\times u_A$.
The angle satisfies $\dot\vartheta=\mathcal A/r_A^2-Y\times\dot Y/|Y|^2$, as in the proof of
\cref{lem:jacobi}(b), and $J=0$ in \eqref{eq:jacHJ} gives $Y\times\dot Y=-(\hat m_1/\hat m_2)\mathcal A$.
Hence $(\sin\vartheta)\dot{}=\cos\vartheta\,\dot\vartheta=-\Gamma\mathcal A$. Next, $u_A\times K(u_A)=0$ and
$u_A\times(Y-\lambda_B u_A)=u_A\times(Y+\lambda_A u_A)=u_A\times Y$, so the first equation in \eqref{eq:jac2} gives
$\dot{\mathcal A}=u_A\times\ddot u_A=m_C\,(u_A\times Y)(\rho^{-3}-r_C^{-3})=\Xi\sin\vartheta$.

(b) The first statement follows from (a), since $|Y|r_A>0$. At a zero of $\sin\vartheta$ the
vector $u_A$ is $r_A\cos\vartheta\,Y/|Y|$. By \eqref{eq:jacpos}, the coordinates of $q_A$, $q_B$, $q_C$
along the unit vector $Y/|Y|$, measured from $q_{AB}$, are $\lambda_B r_A\cos\vartheta$,
$-\lambda_A r_A\cos\vartheta$ and $|Y|$. For $\cos\vartheta=-1$ the coordinates of $A$, $B$, $C$ satisfy
$-\lambda_B r_A<\lambda_A r_A<|Y|$, and for $\cos\vartheta=1$ those of $B$, $A$, $C$ satisfy
$-\lambda_A r_A<\lambda_B r_A<|Y|$.
\end{proof}

\begin{lemma}[Crossing test]\label[lemma]{lem:crossing}
Let $q$ be a solution with $J=0$, defined and collision-free on $[0,\tau_2]$, with $\dot q(0)=0$ and
$\sin\vartheta(0)>0$, and with $|Y|>\lambda_A r_A$ on $[0,\tau_2]$. Suppose that there are continuous
functions $\Xi_{\rm low},\Gamma_{\rm low}>0$ on $[0,\tau_2]$ with $\Xi\ge\Xi_{\rm low}$
and $\Gamma\ge\Gamma_{\rm low}$ on $[0,\tau_2]$, and a point $\tau_1\in(0,\tau_2)$ with
\begin{equation}\label{eq:product}
  \Big(\int_0^{\tau_1}\Xi_{\rm low}\dd t\Big)\Big(\int_{\tau_1}^{\tau_2}\Gamma_{\rm low}\dd t\Big)>1 .
\end{equation}
Then $\sin\vartheta$ has a first zero $\tau_0\in(0,\tau_2)$, $(\sin\vartheta)\dot{}(\tau_0)<0$, and $B$ is in the
middle of $q(\tau_0)$.
\end{lemma}

\begin{proof}
Here $|Y|>\lambda_A r_A>0$, so $\vartheta$ is defined on $[0,\tau_2]$. Suppose that $\sin\vartheta>0$ on
$[0,\tau_2)$. Since $\mathcal A(0)=0$ and $\dot{\mathcal A}=\Xi\sin\vartheta>0$ on $[0,\tau_2)$ by
\eqref{eq:test}, $\mathcal A$ is positive and increasing on $(0,\tau_2]$, and then
$(\sin\vartheta)\dot{}=-\Gamma\mathcal A<0$ there, so $\sin\vartheta$ is decreasing. Hence
$\mathcal A(\tau_1)\ge\sin\vartheta(\tau_1)\int_0^{\tau_1}\Xi_{\rm low}\dd t$ and $\mathcal A\ge\mathcal A(\tau_1)$
on $[\tau_1,\tau_2]$, and
\[
  0\le\sin\vartheta(\tau_2)\le\sin\vartheta(\tau_1)-\mathcal A(\tau_1)\int_{\tau_1}^{\tau_2}\Gamma_{\rm low}\dd t
  \le\sin\vartheta(\tau_1)\Big(1-\int_0^{\tau_1}\Xi_{\rm low}\dd t\int_{\tau_1}^{\tau_2}\Gamma_{\rm low}\dd t\Big)<0,
\]
by $\sin\vartheta(\tau_1)>0$ and \eqref{eq:product}, a contradiction. Thus $\sin\vartheta$ has a first
zero $\tau_0\in(0,\tau_2)$. On $(0,\tau_0]$ the same argument gives $\mathcal A>0$, so
$(\sin\vartheta)\dot{}(\tau_0)=-\Gamma\mathcal A<0$. Since $\Gamma>0$ forces $\cos\vartheta<0$, we have
$\cos\vartheta(\tau_0)=-1$, and \cref{lem:theta2}(b) puts $B$ in the middle of $q(\tau_0)$.
\end{proof}

\subsection{The word \texorpdfstring{$BB$}{BB}}\label{subsec:BB}

Two consecutive syzygies of the same type also occur for the open set of initial conditions of
\cite{MMV}. The following construction gives the word $BB$ at every positive mass triple.

\emph{A collinear central configuration.} The function
$x\mapsto U(x)+\tfrac12\sum_km_kx_k^2$ on the set of real triples $x=(x_A,x_B,x_C)$ with
$x_A<x_B<x_C$, where $U$ is the potential of \eqref{eq:jacHJ} written for the configuration $x$,
tends to infinity at collisions and at infinity, so it attains its minimum at some $x^\circ$. Since
$\partial U/\partial x_k=m_k\sum_{k'\neq k}m_{k'}K(x_{k'}-x_k)$, the derivative in $x_k$ gives
$\sum_{k'\neq k}m_{k'}K(x^\circ_{k'}-x^\circ_k)=-x^\circ_k$, and summing with weights $m_k$ gives
$\sum_km_kx^\circ_k=0$.

\emph{The homothetic collapse.} Let $\varkappa$ be the solution of
$\ddot\varkappa=-\varkappa^{-2}$, $\varkappa(0)=1$, $\dot\varkappa(0)=0$, on its maximal interval
$[0,t_c)$ of positivity. Then $q^\circ(t)=\varkappa(t)x^\circ$ solves \eqref{eq:newton}, because
$K$ is homogeneous of degree $-2$. Since $\tfrac12\dot\varkappa^2=1/\varkappa-1$ and
$\ddot\varkappa\le-1$, the function $\varkappa$ decreases, $t_c\le\sqrt2$, and $\varkappa\to0$ as
$t\to t_c$, for a positive lower bound on $\varkappa$ would bound $\dot\varkappa$ and allow
continuation; consequently $\dot\varkappa(t)\to-\infty$ as $t\to t_c$.

Along $q^\circ$ the vector $u_A=\varkappa(x^\circ_A-x^\circ_B)$ is a negative real number, and
$Y=\varkappa\big(x^\circ_C-(m_Ax^\circ_A+m_Bx^\circ_B)/m_{AB}\big)$ is a positive one, because the centre of
mass of $A$ and $B$ lies between $x^\circ_A$ and $x^\circ_B$; hence $\cos\vartheta=-1$. In the coordinates
of the proof of \cref{lem:theta2}(b), $B$ is at $\lambda_A r_A$ and $C$ at $|Y|$, so $x^\circ_B<x^\circ_C$
gives $|Y|>\lambda_A r_A$; and $C$ is closer to $B$ than to $A$, so $\rho>r_C$. Therefore the values
$\Gamma^\circ$ and $\Xi^\circ$ of $\Gamma$ and $\Xi$ along $q^\circ$ are positive. By
homogeneity, $\Gamma^\circ(t)=\Gamma^\circ(0)\varkappa(t)^{-2}$ and
$\Xi^\circ(t)=\Xi^\circ(0)\varkappa(t)^{-1}\ge\Xi^\circ(0)$.

\emph{Choice of times.} Let $\tau_1=t_c/2$. Since $\varkappa^{-2}=-\ddot\varkappa$,
\[
  \int_{\tau_1}^{\tau_2}\frac{\Gamma^\circ(0)}{2\varkappa^2}\dd t
  =\frac{\Gamma^\circ(0)}2\big(\dot\varkappa(\tau_1)-\dot\varkappa(\tau_2)\big)\longrightarrow+\infty
  \qquad(\tau_2\to t_c),
\]
so we may fix $\tau_2\in(\tau_1,t_c)$ with
$\tfrac12\Xi^\circ(0)\tau_1\cdot\tfrac12\Gamma^\circ(0)\big(\dot\varkappa(\tau_1)-\dot\varkappa(\tau_2)\big)>1$.

\emph{Perturbation.} For $\upsilon>0$ consider the initial data at $t=0$ with all velocities zero,
$Y=Y^\circ(0)$, and $u_A=u_A^\circ(0)+\ii\upsilon$, the positions being given by \eqref{eq:jacpos}. They
are centred with zero momentum, $J=0$ and $H=-U<0$, and $\sin\vartheta(0)>0$ because $Y^\circ(0)$ is a
positive real number. The quantities $\Gamma$, $\Xi$ and $|Y|-\lambda_A r_A$ are continuous
functions of positions and velocities on the open set of collision-free configurations with
$Y\neq0$, which contains $q^\circ([0,\tau_2])$. By \cref{lem:ode}, applied to \eqref{eq:newton} with
positions and velocities as state, for $\upsilon$ small the solution exists and is collision-free on
$[0,\tau_2]$, and these quantities converge uniformly on $[0,\tau_2]$ to their values along
$q^\circ$ as $\upsilon\to0$. For $\upsilon$ small we therefore have
$|\Gamma-\Gamma^\circ|\le\Gamma^\circ(0)/2$, $|\Xi-\Xi^\circ|\le\Xi^\circ(0)/2$ and
$|Y|>\lambda_A r_A$ on $[0,\tau_2]$, the last because $|Y|-\lambda_A r_A$ has a positive minimum along
$q^\circ$. Since $\varkappa\le1$, this gives
\[
  \Gamma\ge\Gamma_{\rm low}=\frac{\Gamma^\circ(0)}{2\varkappa^2},\qquad
  \Xi\ge\Xi_{\rm low}=\frac{\Xi^\circ(0)}2
  \qquad\text{on }[0,\tau_2],
\]
and \eqref{eq:product} holds by the choice of $\tau_2$.

\emph{Conclusion.} \Cref{lem:crossing} gives a first zero $\tau_0\in(0,\tau_2)$ of $\sin\vartheta$, a
transverse syzygy with $B$ in the middle. Since $\dot q(0)=0$, the time reversal of \cref{lem:sym}(i)
has the same data at $t=0$, so by uniqueness $q$ extends to a solution on $(-\tau_2,\tau_2)$ with
$q(-t)=q(t)$; in particular $\area(q)$ is even in $t$. Choose
$\tau_3\in(\tau_0,\tau_2)$ with $\sin\vartheta<0$ on $(\tau_0,\tau_3]$, which is possible because
$(\sin\vartheta)\dot{}(\tau_0)<0$. On $[-\tau_3,\tau_3]$ the syzygies are exactly $-\tau_0$ and $\tau_0$, both
transverse with $B$ in the middle, and the endpoints are not collinear. Hence $BB$ is realized.

\subsection{The word \texorpdfstring{$BA$}{BA}}\label{subsec:BA}

Let $\omega=\sqrt{m_{AB}}$. For $\delta>0$ consider the initial data
\[
  u_A=1,\qquad \dot u_A=\ii\omega,\qquad Y=\delta^{-1},\qquad
  \dot Y=-\frac{\hat m_1}{\hat m_2}\,\omega\delta\,\ii .
\]
By \eqref{eq:jacHJ}, $J=\hat m_1\omega-\hat m_2\delta^{-1}(\hat m_1/\hat m_2)\omega\delta=0$, and since
$\hat m_1\omega^2=m_Am_B$ and $U\ge m_Am_B/r_A=m_Am_B$,
\[
  H\le-\tfrac12m_Am_B+\frac{\hat m_1^2\omega^2\delta^2}{2\hat m_2}<0\qquad\text{for small }\delta.
\]

\emph{The rescaled system.} Put $\tilde Y=\delta Y$. Since $K(z/\delta)=\delta^2K(z)$,
\eqref{eq:jac2} becomes
\[
\begin{aligned}
  \ddot u_A&=-m_{AB}K(u_A)+m_C\delta^2\big(K(\tilde Y-\delta\lambda_B u_A)-K(\tilde Y+\delta\lambda_A u_A)\big),\\
  \ddot{\tilde Y}&=-M\delta^3\big(\lambda_A K(\tilde Y-\delta\lambda_B u_A)+\lambda_B K(\tilde Y+\delta\lambda_A u_A)\big).
\end{aligned}
\]
Together with $\dot\delta=0$, this is a smooth vector field in $(\delta,u_A,\dot u_A,\tilde Y,\dot{\tilde Y})$
on the open set where $u_A$, $\tilde Y-\delta\lambda_B u_A$ and $\tilde Y+\delta\lambda_A u_A$ do not vanish,
including $\delta\le0$. The initial data become $u_A=1$, $\dot u_A=\ii\omega$, $\tilde Y=1$,
$\dot{\tilde Y}=-(\hat m_1/\hat m_2)\omega\delta^2\ii$. At $\delta=0$ the system is
$\ddot u_A=-m_{AB}K(u_A)$, $\ddot{\tilde Y}=0$, and the data $(1,\ii\omega,1,0)$ give the reference
solution
\[
  u_A^\circ(t)=\ee^{\ii\omega t},\qquad \tilde Y^\circ(t)=1,
\]
a circular Kepler motion with a fixed far body. By \cref{lem:ode} on $[0,5\pi/(2\omega)]$, the
rescaled solutions for small $\delta>0$ exist on this interval and converge uniformly to the
reference as $\delta\to0$. Hence $r_A\to1$ and $|\tilde Y|\to1$ uniformly; in particular
$|Y|=|\tilde Y|/\delta>r_A$ for small $\delta$. Then $\rho\ge|Y|-\lambda_B r_A>0$ and
$r_C\ge|Y|-\lambda_A r_A>0$, so the corresponding solution of \eqref{eq:newton} is collision-free, and
both inequalities $|Y|>\lambda_A r_A$ and $|Y|>\lambda_B r_A$ of \cref{lem:theta2}(b) hold.

\emph{Counting zeros.} The angle $\vartheta$ from $Y$ to $u_A$ is also the angle from $\tilde Y$ to $u_A$,
and $\sin\vartheta=\tilde Y\times u_A/(|\tilde Y|r_A)$, $\cos\vartheta=\tilde Y\cdot u_A/(|\tilde Y|r_A)$ and
$(\sin\vartheta)\dot{}=\cos\vartheta\,(\mathcal A/r_A^2-\tilde Y\times\dot{\tilde Y}/|\tilde Y|^2)$ are
continuous functions of the rescaled state where $u_A,\tilde Y\neq0$, and along the reference $\vartheta=\omega t$. Hence,
uniformly on $[0,5\pi/(2\omega)]$,
\[
  \big(\sin\vartheta,\ \cos\vartheta,\ (\sin\vartheta)\dot{}\,\big)\longrightarrow
  \big(\sin\omega t,\ \cos\omega t,\ \omega\cos\omega t\big)\qquad(\delta\to0).
\]
Consider the window $3\pi/4\le\omega t\le9\pi/4$. For small $\delta$: on $|\omega t-\pi|\le\pi/4$ both
$\cos\vartheta$ and $(\sin\vartheta)\dot{}$ are negative; on $|\omega t-2\pi|\le\pi/4$ both are positive;
and on $5\pi/4\le\omega t\le7\pi/4$ we have $\sin\vartheta<0$. At $\omega t=3\pi/4$ and $\omega t=9\pi/4$,
$\sin\vartheta>0$, and at $\omega t=5\pi/4$ and $7\pi/4$, $\sin\vartheta<0$. On each of the two
subintervals around $\pi$ and $2\pi$ the function $\sin\vartheta$ is strictly monotone and changes sign,
so it has exactly one zero there, with nonzero derivative. Thus, on the window, the syzygies are
exactly two transverse instants, at the first $\cos\vartheta=-1$ and at the second $\cos\vartheta=1$,
and the endpoints are not collinear. By \cref{lem:theta2}(b), $B$ and then $A$ are in the middle,
so $BA$ is realized.

\begin{proof}[Proof of \cref{thm:C}]
\Cref{subsec:BB,subsec:BA} realize $BB$ and $BA$ at every positive mass triple, by solutions with
$J=0$ and $H<0$, and \cref{subsec:relabel} transfers these to all nine words.
\end{proof}

\section{Formalization}\label{sec:formal}

\begingroup
\rightskip=0pt plus 3em
\emergencystretch=10em
\hyphenpenalty=1600
The Lean~4 \cite{Lean} sources, built on Mathlib \cite{Mathlib}, are in the directory
\lean{lean} of the project
\begin{center}
\url{https://github.com/andersonwu2000/Asterism-formalizations/tree/acs4-v1/projects/acs4},
\end{center}
and file paths below are relative to the project. For each numbered result, \lean{Paper.lean} indicates whether Lean proves
the statement as given, proves a variant, or leaves the proof to the text.
The file \lean{REVIEW.md} states the main theorems with the
definitions they use.
The definitions that fix the meaning of the statements are in \lean{lean/ACS4/Model.lean} and \lean{lean/ACS4/ShortACSProblem4.lean}. The first contains Newton's equations, collision-free
solutions of energy $-1$ with zero angular momentum on open time domains, the middle body, and
the realization of a word on a compact interval as defined before \cref{thm:C} (non-collinear
endpoints, exactly the listed syzygies, all transverse). By \cref{lem:sym}(iii), energy $-1$ is no
restriction among negative energies. The formal statements are the following.

\emph{\Cref{thm:A}, for negative energy.} In \lean{lean/ACS4/ShortMain.lean},
\lean{short\_exclusion\_consecutive} excludes three consecutive syzygies with $B$ in the middle
for $J=0$, $H<0$ and masses $(\eps a,1,\eps c)$ with $a,c>0$ and $0<\eps\le1/(100(a+c))$.

\emph{\Cref{cor:B}.} For collision-free solutions with $J=0$ and arbitrary negative energy,
\lean{lean/ACS4/ShortACSProblem4.lean} gives the definitions in \cref{def:acs}.
The predicates for infinite words are \lean{RealizesBiInfinite} and \lean{RealizesPeriodic}.
For finite words, \lean{RealizesFiniteACS} adds the two collision limits to \lean{RealizesFiniteOn}.
Under the mass assumptions of \cref{thm:A}, the theorem \lean{short\_corollary\_B} in
\lean{lean/ACS4/ShortMain.lean} excludes every sequence containing $BBB$ and deduces the
failure of all three universal realization statements.

\emph{\Cref{thm:C}.} The proposition \lean{UniversalWords n} of \lean{lean/ACS4/Model.lean} states that
for every positive mass triple every word of length $n$ is realized on a compact interval by a
solution of energy $-1$ with zero angular momentum. The theorem \lean{ACS4.Two.universal\_two} in
\lean{lean/ACS4/TwoMain.lean} proves \lean{UniversalWords 2}, and
\lean{ACS4.Short.universal\_two\_and\_not\_three} in \lean{lean/ACS4/ShortFinal.lean} proves
\lean{UniversalWords 2 $\land$ $\neg$ UniversalWords 3}.

The case of zero energy in \cref{thm:A} is proved in the text only. The formal proof of
\cref{thm:A} follows \cref{sec:proof}, except that changes of the nearer body are handled by real
induction on the time interval instead of the analyticity argument of \cref{lem:pieces}; the
formal proof of \cref{thm:C} follows \cref{sec:two}.
\par\endgroup

\section{Author contributions}\label{sec:contrib}

Chih-Yao Wu coordinated the research and the preparation of the manuscript. AI agents produced the mathematical arguments, the Lean formalization and
the manuscript drafts.

\end{document}